\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,fancyhdr,microtype}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\definecolor{blue}{RGB}{24,61,97}
\definecolor{jade}{RGB}{0,112,107}
\definecolor{rust}{RGB}{165,64,26}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\OPT}{\mathrm{OPT}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\R}{\mathcal R}
\newcommand{\M}{\mathcal M}

\hypersetup{pdftitle={An efficient approximation scheme for weighted vertex cover of rectangles},pdfauthor={Klaus Jansen}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries An efficient approximation scheme for\\[4pt]weighted vertex cover of rectangles}\\[12pt]
{\large Klaus Jansen}\\[3pt]
Kiel University, Germany\\[5pt]
Revised 2 January 2027
\end{center}
\begin{abstract}
A vertex cover of a family of rectangles contains at least one member
of each intersecting pair. Given the rectangles and their weights,
we obtain a deterministic $(1+\varepsilon)$-approximation in
$2^{2^{O(1/\varepsilon)}}|I|^{O(1)}$ time. The rectangles may cross,
and neither the aspect ratios nor the weight ratios are bounded.

The main step is an additive approximation for maximum weight
independent set. A geometric dissection can require many boundary
coordinates. Guessing them independently makes the degree of the
polynomial depend on the accuracy. We show how to locate each
connected group of rectangles from one input corner and local
weighted quantiles. A second rounding step lets us combine groups
without enumerating tuples of starting corners.

We also give faster algorithms for bounded degeneracy and for a
supplied branch decomposition of bounded sim-width. We construct
rectangle graphs that retain sim-width $\Omega(\sqrt n)$ after
deletion of a small constant fraction of their vertices. Even on
these graphs a short list of approximate neighborhoods can suffice.
\end{abstract}

\section{Introduction}\label{intro}

Consider a map with a set of rectangular labels at fixed positions.
Overlapping labels cannot all be displayed. If suppressing a label
has a cost, the objective is to remove labels of minimum total cost
so that the remaining labels are disjoint. This is weighted vertex
cover on the intersection graph of the labels.

There is an immediate connection with maximum weight independent set
(MWIS). Maximizing the weight kept is equivalent to minimizing the
weight removed. The two approximation questions require more care.
Suppose one label of weight one meets 999 disjoint labels of weight
one. Keeping 990 of the disjoint labels attains more than $99\%$ of
the optimum packing weight. Its complement costs ten times the
minimum cover weight. A half-integral relaxation will allow us to
avoid this loss. The main question then concerns the running time
of the packing algorithm.

\subsection{Problem and results}
The input is an indexed family $\R$ of $n$ closed axis-parallel
rectangles with rational coordinates and nonnegative rational weights.
Two indices are adjacent in $G$ precisely when their rectangles
intersect, including at the boundary. The representation is given.
Write $V$ for the vertex set and $w(S)=\sum_{v\in S}w_v$ for a
subfamily $S$. A \emph{packing} is an independent set in $G$.
A \emph{cover} meets every edge. Write $W=w(V)$, $\OPT$ for the
maximum packing weight, and $\tau$ for the minimum cover weight.
Complementation gives $\tau+\OPT=W$.

For $0<\varepsilon<1$ put $p=\ceil{1/\varepsilon}$.
Then $1/p\le\varepsilon$ and $p<2/\varepsilon$. We count bit
operations. The binary input length $|I|$ includes the accuracy
parameter and any additional data specified in the respective
theorem. The number $n$ always refers to the original input.
We treat $n<2$ directly. Logarithms are binary except for $\ln$.
All hidden constants are absolute. An efficient polynomial-time
approximation scheme (EPTAS) has time $f(p)|I|^{O(1)}$ with
a polynomial degree independent of $p$.

\begin{theorem}[Arbitrary rectangles]\label{main}
There is a deterministic EPTAS for weighted vertex cover of rectangles.
It returns a cover of weight at most $(1+1/p)\tau$ in time
\[
                       2^{\,2^{O(p)}} |I|^{O(1)} .
\]
\end{theorem}

We obtain faster bounds under two structural assumptions. Both
bounds are single exponential in a polynomial in $p$ when the
additional parameter is polynomial in $p$.
The \emph{degeneracy} $d$ of a graph is the least integer such that
every nonempty induced subgraph has a vertex of degree at most $d$.
Set $D=d+1$.
\begin{theorem}[Degeneracy]\label{deg}
A deterministic $(1+1/p)$-approximation for weighted vertex cover
of rectangles can be computed in time
\[
              2^{O(p^2D\log^3(2pD))}|I|^{O(1)} .
\]
No decomposition is required as input.
\end{theorem}

A \emph{layout} is a tree of maximum degree three with the input
vertices as leaves. Each tree edge partitions the leaves into two
sets. A crossing edge of the graph has an end on each side.
The \emph{sim-width} of a layout is the largest size, over its
cuts, of a matching of crossing edges whose endpoints induce
exactly that matching in $G$~\cite{KKST}. The sim-width of a
graph is the minimum over layouts.

\begin{theorem}[Supplied layout]\label{simintro}
Given a layout of sim-width at most $s$ and the bound $s$, a
deterministic $(1+1/p)$-approximation for weighted vertex cover
of rectangles can be computed in time
\[
                 2^{O(p^2(s+1)\log(2p(s+1)))}|I|^{O(1)} .
\]
\end{theorem}

For example, $m$ horizontal bars meeting $m$ vertical bars can
give $K_{m,m}$. Its degeneracy is $m$, but every layout has
sim-width at most one. Conversely, Theorem~\ref{deg} does not
require finding a layout. We will also see why even allowing the
deletion of inexpensive vertices does not guarantee a useful
sim-width bound on arbitrary inputs.

\subsection{Related work and comparison}

Bar-Yehuda, Hermelin and Rawitz~\cite{BHR} gave an EPTAS for
unweighted noncrossing rectangle families and a
$(3/2+\varepsilon)$-approximation for arbitrary rectangle families,
including the weighted case. In the noncrossing setting the
difference of one rectangle and another is connected whenever
nonempty. A horizontal bar passing all the way through a vertical
bar shows why arbitrary families are different. Corollary~\ref{noncrossing}
will give a single exponential scheme for noncrossing families
with arbitrary weights. The arrangement of arbitrary rectangles
can contain quadratically many intersections even at depth two.

Two related geometric results illustrate the role of the
intersection pattern. Baker~\cite{Baker} uses layers to reduce
planar problems to graphs of bounded outerplanarity. Erlebach,
Jansen and Seidel~\cite{EJS} use shifting at several scales to
obtain a PTAS for minimum weight vertex cover of represented disk
graphs. Even a noncrossing rectangle family can contain arbitrarily
large cliques. In Section~\ref{sparse} we first reduce their weights
and then use the corners of the rectangles to bound the number of
edges in every induced subgraph.

Nemhauser and Trotter~\cite{NT} established the structure of the
vertex packing relaxation that underlies our reduction. Har-Peled
\cite{HP} explicitly formulated the approximation transfer from
independent set on induced subgraphs to vertex cover. In particular
his Theorem~3.2 gives a quasi-polynomial scheme for weighted polygons,
including rectangles, using the result of Adamaszek, Har-Peled and
Wiese~\cite{AHW}. The earlier rectangle QPTAS of Adamaszek and
Wiese~\cite{AW} also gives such a cover bound.

Three recent public preprints change the comparison with MWIS.
Kisfaludi-Bak~\cite{K} proved a rectangle dissection theorem and
obtained a deterministic PTAS with exponent $2^{O(p\log p)}$ in $n$.
Basu Roy~\cite{BR} sharpened the underlying segment construction,
reducing the exponent to $2^{O(p)}$. Jansen~\cite{J} showed how
to use a segment dissection of complexity $B$ with exponent
$O(p(1+\log B)^2)$. Thus $B=2^{O(p)}$ gives exponent $O(p^3)$.
Applying the cover reduction to each of these packing algorithms
gives the corresponding entries in Table~\ref{tab:comparison}.
The rows marked as consequences refer to this deduction.
In particular, the cubic exponent refers to the packing PTAS
in the public Hexagon preprint of 1 January 2027. The fixed-degree
cover bound below requires a separate algorithm.

\begin{table}[htbp]
\centering\small
\caption{Approximation for vertex cover on represented rectangle
graphs, with $p=\ceil{1/\varepsilon}$ and $D=d+1$.
The time column omits a fixed polynomial in $|I|$.
The first row concerns unit weights. All other rows allow arbitrary
weights. A consequence uses the cited MWIS algorithm with the
cover reduction.}\label{tab:comparison}
\vspace{4pt}
\renewcommand{\arraystretch}{1.32}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}p{.48\linewidth}p{.154\linewidth}l@{}}
\toprule
Source and scope & Ratio & Time factor\\
\midrule
Bar-Yehuda et al.~\cite{BHR}, noncrossing
 & $1+\varepsilon$ & $2^{\mathrm{poly}(p)}$\\
Bar-Yehuda et al.~\cite{BHR}, general
 & $3/2+\varepsilon$ & $2^{\mathrm{poly}(p)}$\\
Har-Peled~\cite{HP} via~\cite{AHW}
 & $1+\varepsilon$ & $n^{\mathrm{poly}(\log n,p)}$\\
Kisfaludi-Bak~\cite{K}, consequence
 & $1+\varepsilon$ & $n^{2^{O(p\log p)}}$\\
Basu Roy~\cite{BR}, consequence
 & $1+\varepsilon$ & $n^{2^{O(p)}}$\\
Jansen~\cite{J}, consequence
 & $1+\varepsilon$ & $n^{O(p^3)}$\\
\midrule
\textbf{This paper}, arbitrary rectangles
 & $1+\varepsilon$ & $2^{2^{O(p)}}$\\
\textbf{This paper}, degeneracy $d=D-1$
 & $1+\varepsilon$ & $2^{O(p^2D\log^3(2pD))}$\\
\textbf{This paper}, noncrossing
 & $1+\varepsilon$ & $2^{O(p^3\log^3(2p))}$\\
\textbf{This paper}, supplied layout of sim-width $s$
 & $1+\varepsilon$ & $2^{O(p^2(s+1)\log(2p(s+1)))}$\\
\bottomrule
\end{tabular}
\end{table}

The comparison depends on the relative sizes of $p$ and $n$.
For example, doubling $p$ multiplies the cubic term in the exponent
of the earlier PTAS by eight. The polynomial degree in
Theorem~\ref{main} stays fixed, at the price of a doubly
exponential factor in $p$. For moderate $n$ the earlier PTAS
can have a smaller bound. One may run both methods in parallel
and use the first answer.
The improvement comes from allowing additive error relative to
the total weight on the residual graph. For MWIS, that weight
can exceed the optimum by an arbitrarily large factor, as a
clique with equal weights illustrates.

The layout algorithm uses neighborhoods across cuts.
Bergougnoux, Korhonen and Razgon~\cite{BKR} studied exact independent
set algorithms with one-sided induced matching bounds. Here we
round neighborhoods by weight using four orders of the rectangle
endpoints. This gives a fixed polynomial degree for the cover
approximation. Section~\ref{obstruct} separates the quality of
such approximations from the exact sim-width of a graph.

\subsection{Main ideas and organization}
Section~\ref{algorithm} describes the algorithm in execution order.
After a minimum cut we work on an instance where a loss of
$W/(2p)$ in packing is affordable. A dissection of an optimum
packing specifies regions that the algorithm does not know.
Section~\ref{geom} shows how to obtain such regions using three
segments per rectangle and how to balance the resulting tree.
The segment argument is included in the appendix.

There are two reasons why directly guessing the regions is expensive.
First, a region can have many independent coordinates.
Section~\ref{local} groups the packed rectangles inside it by their
positions relative to its boundary lines. One input corner locates a
whole connected group. Local weighted quantiles suffice to move
from one type to its neighbors. Second, different groups can be far
apart. Section~\ref{combine} rounds the places where stored answers
are used, allowing the algorithm to select those answers separately.
Section~\ref{analysis} proves the guarantee by summing errors over
the levels of the balanced tree.

Section~\ref{sparse} develops the algorithm for bounded degeneracy.
Sections~\ref{vc} and~\ref{obstruct} give the layout algorithm and
its limitation. Section~\ref{end} discusses open questions.

\paragraph{How to read the proofs.}
For Theorem~\ref{main} it suffices to read Sections~\ref{algorithm}--\ref{analysis},
taking Theorem~\ref{segmentbound} as the geometric input. The
appendix supplies its proof. For the faster schemes, start with
Lemma~\ref{half}. Section~\ref{sparse} then treats separators.
The layout argument in Section~\ref{vc} uses only the elementary
clique reduction of Lemma~\ref{clique} from that section.
Thus the two faster schemes can be read independently of the
geometric dissection.

\section{The algorithm for arbitrary rectangles}\label{algorithm}

\subsection{One minimum cut}
We first recall the reduction of~\cite{NT,HP}. Solve the edge
relaxation
\[
  \min\sum_{v\in V} w_v x_v,\qquad
  x_u+x_v\ge1\quad(uv\in E),\qquad 0\le x_v\le1\quad(v\in V).
\]
Make two copies of every vertex, one on the left and one on the
right, of weight $w_v/2$ each. Insert the two opposite-side copies
of every edge. Use arcs from the source to the left copies and from
the right copies to the sink of capacities equal to the copy
weights. Each internal arc goes from left to right with capacity
$W+1$. Compute a minimum cut, for instance by the shortest augmenting
path algorithm of Edmonds and Karp~\cite{EK}. Take the left copies
on the sink side and the right copies on the source side. Set $x_v$
to the average of the two membership indicators. Let $Z,H,F$ be
the classes with values $0,1/2,1$, respectively.

\begin{lemma}\label{half}
If a packing algorithm achieves additive error at most $W/(2p)$
on every input, one application to $H$ and polynomial additional
work give a cover of weight at most $(1+1/p)\tau$.
\end{lemma}
\begin{proof}
The cut costs at most $W$, so it cuts no internal arc. Its selected
copies form a cover of the bipartite graph. Conversely a cover
of the copies specifies a cut of the same cost by putting each
copy on the indicated side. Averaging the two edge constraints
for each original edge proves feasibility of $x$. To see its
optimality, extend any fractional solution to both copies.
For $t$ uniform on $[0,1]$ take left copies of value at least $t$
and right copies of value at least $1-t$. This covers all edges
and has expected cost equal to the fractional objective.
The minimum cut therefore attains the relaxation optimum.

Every neighbor of $Z$ belongs to $F$. For any integral cover $C$
let $A=F\setminus C$. Then $N(A)\cap Z\subseteq C$. Changing the
fractional values on $A$ and $N(A)\cap Z$ to one half preserves
every constraint. The objective change is
$(w(N(A)\cap Z)-w(A))/2$, which must be nonnegative. Hence
$F\cup(C\cap H)$ is a cover of weight at most $w(C)$. In particular
\[
              \tau=w(F)+\tau(H),\qquad \tau(H)\ge w(H)/2.
\]
For the inequality, any improvement of the fractional solution
on $H$ would extend to the original graph. If $S$ is the returned
packing on $H$, output $F\cup(H\setminus S)$. Its excess cost is
\[
 w(H)-w(S)-\tau(H)=\OPT(H)-w(S)
        \le w(H)/(2p)\le\tau(H)/p\le\tau/p .
\]
\end{proof}

\paragraph{Computing the cut.}
For completeness, start with zero flow. An arc of capacity $c$
and flow $f$ permits a forward increase of $c-f$ and a backward
increase of $f$. Use breadth-first search on the positive residual
arcs and send the smallest available capacity along a shortest
source-to-sink path. When no such path exists, the reachable
vertices give a minimum cut. Every arc leaving them is saturated
and every arc entering them has flow zero, so the cut capacity
equals the flow value, a lower bound for every cut by conservation.

To see polynomial termination, let $\ell$ be the distances from the
source before an augmentation. Every remaining arc $uv$ satisfies
$\ell(v)\le\ell(u)+1$. A new arc reverses a path arc and thus also
satisfies this inequality. No formerly unreachable vertex becomes
reachable. Hence distances never decrease. A saturated residual arc
$uv$ can be saturated again only after an augmentation through $vu$.
Since $\ell(v)=\ell(u)+1$ at the first saturation, the distance to
$u$ has then increased by at least two. Every augmentation saturates
an arc, so there are at most a linear number per directed arc.
Scaling by twice the product of the weight denominators keeps
all flows integral with polynomial bit length.

\paragraph{Consequences for packing algorithms.}
On $H$ we have $\OPT(H)=w(H)-\tau(H)\le\tau(H)$. Thus a
multiplicative packing guarantee of $1-1/p$ loses at most
$\tau(H)/p$ there. This proves the transfer used in
Table~\ref{tab:comparison}. Lemma~\ref{half} permits the
weaker additive guarantee even when $\OPT(H)$ is small.

From here on, $W$ and $\OPT$ refer to the current packing input
unless a subfamily is specified. Zero-weight vertices may be put
in the cover first. If the residual is empty the reduction is
complete. In the label example the center is forced into the
cover by the relaxation, leaving no packing problem.

\subsection{Coordinates and the packing benchmark}
Replace all endpoints on an axis by their distinct ranks times
eight. Put starts before ends at a tie, using indices to resolve
remaining ties. Two original closed intervals meet exactly when
the new ones meet. This also handles degenerate input rectangles.
Use the frame $[0,16n+8]^2$.
Throughout Sections~\ref{algorithm}--\ref{analysis}, an \emph{input
corner} means a corner after this transformation. Even an original
point or line segment now has four distinct corners. We keep the
original coordinates for the noncrossing test in Corollary~\ref{noncrossing}.

A \emph{mask} is a finite union of closed axis-parallel boxes of
positive area, possibly with holes and several components. Its
supports are the lines containing its boundary sides. A collection
of lines defines a grid. We describe a mask by its support
coordinates and the occupied open grid cells, taking their closures.
When taking unions, intersections and differences of masks, we
retain the closures of the two-dimensional parts. For a mask $P$
let
\[
 \R(P)=\{R\in\R:R\subseteq\intr P\},\qquad W(P)=w(\R(P)).
\]
Candidates of masks with disjoint interiors are disjoint families,
and their packings can be combined.

A \emph{comparison tree} has the frame at the root and a mask at
each node. The children lie in their parent and have pairwise
disjoint interiors. Unused space is allowed. Each member of a
packing lies strictly inside a different leaf. For an integer
$B\ge4$ let $V_B$ be the greatest weight of a packing admitting
such a tree with at most $B$ children per node and at most $B$
support lines per axis per mask. The empty packing is allowed.
No description of the tree is supplied to the algorithm.

\begin{theorem}[Additive approximation]\label{transfer}
For every such $B$ and rational $0<\xi<1$ one can deterministically
compute a packing of weight at least $V_B-\xi W$ in time
\[
                    (2B/\xi)^{O(B^9)} |I|^{O(1)} .
\]
\end{theorem}
Here $|I|$ includes the encodings of $B$ and $\xi$. 
Section~\ref{geom} supplies $B=2^{O(p)}$ with
$V_B\ge(1-1/(4p))\OPT$. Set $\xi=1/(4p)$. The two errors sum to
at most $W/(2p)$, as required by Lemma~\ref{half}.

\subsection{Building the table}
We first choose the geometric bounds in the first two groups of
Table~\ref{parameters}. Then we choose two error tolerances.
The comparison tree explains the sizes of these parameters.
The algorithm constructs only the list and the table of packings.

\begin{table}[htbp]
\centering\small
\caption{Parameters for the packing algorithm in Sections~\ref{algorithm}--\ref{analysis}.
The inputs are the bound $B$ and the additive error fraction $\xi$.}
\label{parameters}
\vspace{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llp{.535\linewidth}@{}}
\toprule
Symbol & Value & Role\\
\midrule
$L$ & $1+\ceil{\log(16n+8)}$ & Number of possible radii on each axis\\
$C_n$ & $576L^2$ & Overlap bound for all masks at one depth\\
$D_0$ & $2\ceil{\log n}$ & Maximum height after balancing\\
$a$ & $2B$ & Supports per axis in a balanced node\\
$g$ & $B+1$ & Children of a balanced node\\
\midrule
$h$ & $a^4$ & Types per node and boxes per list member\\
$b$ & $2h$ & Box coordinates per axis in a list member\\
$r$ & $gh$ & List members needed by all children together\\
\midrule
$\lambda$ & $\xi/(8h(D_0+1)C_n)$ & Local corner mass used in Step 1\\
$\delta$ & $\xi/(2r(D_0+1))$ & Weight allowance per position in Step 3\\
\bottomrule
\end{tabular}
\end{table}

These values come from splitting the allowable loss $\xi W$
equally between two operations. In each of $D_0+1$ levels, building
masks costs at most $4h\lambda C_nW$ and combining packings costs
at most $r\delta W$. Both expressions equal $\xi W/(2(D_0+1))$.
The factor $C_n$ accounts for rectangles outside the current region
that affect a local quantile. Lemma~\ref{overlap} explains why it
suffices to pay this factor once per level.

Algorithm 1 summarizes the computation between the minimum cut and
the final complementation. The four steps below specify the choices
in the algorithm.
 
\begin{figure}[htbp]
\centering
\begin{minipage}{.97\linewidth}
\hrule\smallskip
\textbf{Algorithm 1. Packing on the half-integral residual}\par
\smallskip\small
\textit{Input.} Ranked rectangles, frame $P_0$, parameters $B$ and $\xi$.
\quad\textit{Output.} A packing in $P_0$.
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\quad\=\kill
Build $\M$ by Step 1, including $P_0$.\\
\textbf{for each} $P\in\M$ \textbf{do}\\
\> $S_P^0\gets$ a heaviest singleton in $\R(P)$, or $\varnothing$ if there is none.\\
\textbf{for} $j=1,\ldots,D_0$ \textbf{do}\\
\> \textbf{for each} $P\in\M$ \textbf{do}\\
\>\> $S_P^j\gets S_P^{j-1}$. If $W(P)=0$, continue to the next mask.\\
\>\> \textbf{for each} admissible tuple $(A_1,\ldots,A_s)$ of Step 3 \textbf{do}\\
\>\>\> \textbf{for} $i=1,\ldots,s$ \textbf{do}\\
\>\>\>\> $T_i\gets$ a heaviest $S_Q^{j-1}\cap\R(P)\cap\R(A_i)$ over $Q\in\M$.\\
\>\>\> If $\sum_i w(T_i)>w(S_P^j)$, set $S_P^j\gets\bigcup_i T_i$.\\
\textbf{return} $S_{P_0}^{D_0}$.
\end{tabbing}
\hrule
\smallskip
All scans in round $j$ read round $j-1$. Only the current best answer
for $P$ is updated. The choice of $Q$ is made anew for each $i$.
\end{minipage}
\end{figure}

\paragraph{Step 1. Construct one list of masks.}
Place weight $w(R)$ at each corner of each rectangle $R$. Start
a sequence at any input corner. Around the current point take a box
whose two radii are independently chosen powers of two from $1$
through $2^{L-1}$. On each axis sort the coordinates of the corners
inside the box, accumulating mass. Mark a coordinate and reset
the accumulated mass to zero whenever the mass first exceeds
$\lambda$ times the total corner mass in the box. Consider equal
coordinates together.

Choose two marked coordinates on each axis, allowing equality,
and extend the resulting box by one unit on each side.
Store the union of all boxes produced so far as a list member.
As the next center use any pair of marked coordinates from a
single earlier search box, including the latest one. Try all
sequences of at most $h$ steps, stopping if there is no choice.
Add the frame. Denote the resulting list by $\M$.
Section~\ref{local} explains why a single starting corner suffices
for each list member.

\paragraph{Step 2. Initialize.}
For each $P\in\M$ keep an actual packing $S_P^0$, consisting
of a heaviest candidate of $P$ or the empty set if none exists.

\paragraph{Step 3. Combine answers for $D_0$ rounds.}
For each round $j$ and output mask $P$, form small coordinate
lists from the endpoints of $\R(P)$ by the rule of
Section~\ref{combine}. The lists depend only on $P$ and can be
reused. If $W(P)=0$ keep the empty answer.
Otherwise enumerate up to $r$ auxiliary masks $A_1,\ldots,A_s$
on these coordinates, with disjoint interiors. Each auxiliary mask is a union of at most
$h$ boxes and thus has at most $b$ lines per axis. For this choice the score is
\[
            \sum_{i=1}^{s}\ \max_{Q\in\M}
          w\bigl(S_Q^{j-1}\cap\R(P)\cap\R(A_i)\bigr).
\]
For each summand store the maximizing restricted packing. Keep
the best union or $S_P^{j-1}$, whichever is heavier, as $S_P^j$.
The inner maximum is a scan of $\M$ for one position at a time.
Moving it outside the sum and trying all tuples of $Q$ would
introduce a power of $n$ depending on $r$.

\paragraph{Step 4. Return a cover.}
Return the final frame packing and take its complement on $H$.
Add the vertices fixed in the cover. The stored sets give the
indices of the answer directly. Ties throughout the algorithm can
be broken by input order. No optimum packing or dissection is computed
as an intermediate step.

\paragraph{Example.}
Suppose two auxiliary masks divide the frame at a vertical line.
The first stored answer offers two disjoint rectangles of weights
$7$ and $3$ on the left and a rectangle of weight $1$ across the
line. A second answer offers a rectangle of weight $9$ on the
right. Restriction retains the two left rectangles and the right
one, of total weight $19$, even if the two original masks overlap.
The crossing rectangle is unavailable at this split. The algorithm
also tries other positions of the line.

\paragraph{Example of the cover reduction.}
Take three pairwise intersecting rectangles of weights $4,5,6$.
The half-integral solution has value $15/2$. Indeed, multiplying
the three edge constraints for pairs $(4,5),(4,6),(5,6)$ by
$3/2,5/2,7/2$, respectively, gives this lower bound, and equality
forces all three values to be $1/2$. All vertices therefore reach
the packing step. With $p=4$, the additive allowance is $15/8$.
A packing of weight $5$ would meet that guarantee and yield a cover
of weight $10$ against optimum $9$. In fact the initial frame
answer already keeps weight $6$, so the algorithm finds the
optimum here.

\section{From segments to a balanced comparison tree}\label{geom}

\subsection{The geometric input}
A \emph{dissection} is a tree of masks rooted at the frame. The
children at a split cover their parent and have disjoint interiors.
We call the masks regions as well. Count one turn at a grid vertex
with one or three occupied quadrants, two at a vertex with two
opposite occupied quadrants, and zero otherwise. The number of
turns is the number of boundary sides, counting the two incidences
at a diagonal contact separately. The complexity is the largest
total number of sides of a parent and its immediate children,
also counting each leaf alone. To isolate a collection of segments
means to place them strictly inside distinct leaves.

We use the segment dissection method of Kisfaludi-Bak~\cite{K}
with the single exponential dependence obtained by Basu Roy~\cite{BR}.
We give the precise form needed here. Appendix~\ref{app} contains
a proof so that the geometric hypotheses can be checked directly.
\begin{theorem}\label{segmentbound}
For an integer $p\ge2$, consider any $N$ pairwise disjoint closed
axis-parallel segments of positive length strictly inside a frame,
no two on a common supporting line. A dissection of complexity
$2^{O(p)}$ isolates at least $(1-1/(100p))N$ of the segments.
\end{theorem}

\paragraph{Checking the parameters against the literature.}
In Basu Roy~\cite[Section~1.3, Theorem~2]{BR}, take
$j=\max\{3,\ceil{100p/64}\}$. The loss fraction is at most
$1/(64j)\le 1/(100p)$, and the complexity is $2^{O(j)}=2^{O(p)}$.
The definition there allows unions of grid rectangles, counts all
immediate children with the parent, and assigns the retained
segments to distinct leaves by strict containment. These are precisely
the properties used below. The same specialization appears in
Jansen~\cite[Lemma~1.5]{J}.

\subsection{Three groups of segments per rectangle}
The following conversion exploits the fact that our algorithm
allows regions with holes. When a cut first reaches a box around
a rectangle, we can set that box aside as a leaf. We must control
how many of the holes left behind meet any later region.

\begin{lemma}\label{bridge}
There is an absolute integer $c$ such that for $B=2^{cp}$,
\[
                 V_B\ \ge\ (1-3/(100p))\OPT .
\]
\end{lemma}
\begin{proof}
Fix an optimum packing of positive-weight rectangles. The empty
case is immediate. Clear the denominators of the weights for this
proof. For each rectangle $R$ in the packing take a slightly larger
closed box $D_R$ containing $R$ in its interior, and then a still
larger box $E_R$ containing $D_R$ in its interior. All $E_R$ can be
chosen disjoint and strictly inside the frame by finiteness and
positive separation.

For each $R$ choose a short closed interval $J_R$ of positive
length strictly inside the vertical projection of $D_R$. Make all
these intervals pairwise disjoint, even for boxes that are far apart
horizontally. To do so, first choose distinct interior heights and
then sufficiently short intervals around them. Draw three groups
of segments in $\intr E_R$, with $w_R$ segments per group.
\begin{enumerate}
\item Horizontal segments at different heights in $\intr J_R$
extend strictly beyond both vertical sides of $D_R$.
\item Lower vertical segments start below $D_R$ and end at the
lower height of $J_R$.
\item Upper vertical segments start at the upper height of $J_R$
and end above $D_R$.
\end{enumerate}
All vertical segments have abscissae strictly between the two
vertical sides of $D_R$. Choose all these abscissae distinct
throughout the packing. The segments are pairwise disjoint.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.79cm,font=\small]
\draw[gray,dashed] (0,0) rectangle (5.5,4.4);
\draw[blue,thick] (.6,.6) rectangle (4.9,3.8);
\fill[jade!15] (.6,1.9) rectangle (4.9,2.55);
\draw[jade,very thick] (.25,2.23)--(5.25,2.23);
\draw[jade,very thick] (2,.22)--(2,1.9) (3.4,2.55)--(3.4,4.19);
\draw[rust,thick,dashed] (4.2,-.18)--(4.2,4.62);
\fill[rust] (4.2,2.23) circle (2.7pt);
\node at (.35,4.06) {$E_R$};
\node[blue] at (1.01,3.41) {$D_R$};
\draw[blue] (5,1.9)--(5.14,1.9)--(5.14,2.55)--(5,2.55);
\node[blue,anchor=west] at (5.5,2.22) {$J_R$};
\begin{scope}[xshift=7.6cm]
\draw[blue,thick] (0,.6) rectangle (4.4,3.8);
\fill[jade!15] (0,1.9) rectangle (4.4,2.55);
\draw[jade,very thick] (-.35,2.23)--(4.74,2.23);
\draw[jade,very thick] (1.25,.22)--(1.25,1.9) (2.85,2.55)--(2.85,4.19);
\draw[rust,thick,dashed] (-.54,2.44)--(4.96,2.44);
\draw[rust,thick,dashed] (-.54,1.2)--(4.96,1.2);
\fill[rust] (1.25,1.2) circle (2.7pt);
\end{scope}
\end{tikzpicture}
\caption{One isolated segment from each group. A vertical side
traversing the box would hit the horizontal segment. A horizontal
side can traverse it without meeting a segment only at a height in
the shaded interval.}\label{fig:three}
\end{figure}

Apply Theorem~\ref{segmentbound} to $3\OPT$ segments. Discard $R$
if some group has no isolated member. Such a loss accounts for
at least $w_R$ unisolated segments, so the discarded weight is at
most $3\OPT/(100p)$. Choose one isolated segment per group for
every surviving rectangle.

No boundary side of any dissection region meets a chosen segment.
Indeed the segment lies in the interior of its leaf and of every
ancestor. Any incomparable region is a closed union of cells
with interior disjoint from the leaf, hence avoids its interior.
A vertical boundary side meeting $D_R$ without an endpoint in
$D_R$ would traverse its full height and hit the chosen horizontal
segment. Thus a vertical side meets at most two surviving boxes.
The same reasoning for a horizontal side leaves the possibility
that its height is in $J_R$ (Figure~\ref{fig:three}). This can
happen for only one box, so a horizontal side meets at most three.

Follow a surviving $D_R$ down the dissection while it lies strictly
inside one child. This process stops at a split, since $D_R$ meets
three segments isolated in distinct leaves. At that split create
one extra leaf with mask $D_R$. The box meets some child boundary
by connectedness and coverage. If the dissection has complexity $q$,
at most $3q$ extra leaves are created at a split.

For each original node remove the boxes set aside at its strict
ancestors, using the closed cell difference of Section~\ref{algorithm}.
Omit empty or unused subtrees. An earlier box meeting the original
node mask must meet its boundary. Otherwise the entire box would
lie in its interior, hence in the interior of the child through
which we descended when the box was set aside, a contradiction.
Thus at most $3q$ earlier boxes affect this mask. Its boundary
uses only original supports and the supports of these boxes.
The new leaves at the present node lie strictly inside the modified
parent because all the boxes are disjoint. They have disjoint
interiors from the modified original children. As every nonempty
child has at least four sides, the arity is at most $q/4+3q$.
An earlier box introduces at most two supports per axis, so the
number of supports per axis is at most $q+2(3q)=7q$. Both bounds
are independent of the number of ancestors. The resulting comparison tree proves
the lemma. The segment copies were used only to prove existence.
\end{proof}

\subsection{Balancing while retaining few supports}
We need logarithmically many levels to sum the losses in the
algorithm. Splitting a tree at a centroid repeatedly can leave
many excluded subtrees. The next argument allows only one exclusion
at a time and halves the number of assigned rectangles in two steps.

\begin{lemma}[Balancing]\label{balance}
A comparison tree with at most $B$ children per node and at most $B$
supports per axis in each mask can be changed to one for the same packing
with height at most $D_0=2\ceil{\log n}$, arity at most $g=B+1$ and at most $a=2B$ lines
per axis. We can require that each support line is at distance at least
two from every parallel line through an input endpoint.
\end{lemma}
\begin{proof}
In the empty case use just the frame. Otherwise first move all nonframe lines of the finite original tree simultaneously,
preserving their order on each axis. Lines coincident with an input
coordinate can be sent to the gap on its right. Within each gap place
the lines in their prescribed order with distance at least two from
the ends. An increasing change of each coordinate on the masks preserves
the tree relations. Keep the input rectangles fixed. To see why strict
containment persists even at a tie, consider the grid of all original
mask lines. Every cell whose closure met an assigned rectangle was
present in its leaf, by strict containment. Moving lines breaks ties
with endpoints but never reverses strict comparisons with them. Thus
each cell whose closure meets that rectangle after the move already
met it in closure before the move. These cells cover a neighborhood
of the rectangle. No positive lower bound between mask lines is needed.

Write $X_u$ for an original region. Work with the subtree at $u$,
optionally excluding the subtree at a proper descendant $v$. Its
region is $X_u$ or $\overline{\operatorname{int}(X_u)\setminus X_v}$.
An assigned rectangle in a remaining leaf avoids $X_v$ because the
interior of its leaf region is disjoint from the closed union of cells
$X_v$. Each new region uses only lines of $X_u,X_v$.

Drop empty tasks and stop at one assigned rectangle. For $m\ge2$
remaining rectangles and no exclusion, follow a child carrying more
than $m/2$ while possible. At the final node $y$ take as new tasks
the original subtree at $u$ excluding $y$, and each full child subtree
of $y$. Omit the outside task if $u=y$. Every new task has at most
$m/2$ rectangles.

With an exclusion $v$, let $y$ be the last node on the path from $u$
to $v$ carrying more than $m/2$ remaining rectangles below it, and
$z$ its next node on that path. Use the same split, excluding $v$
from the task at $z$ (dropping it when $z=v$). All regions are
nested as required and have disjoint sibling interiors by construction.
Only a full child task could carry more than half, and its next step
halves the count. The height bound follows.
\end{proof}

\section{Finding a small list of inner masks}\label{local}
Consider a node mask $X$ after balancing. We want a short global list
of masks such that a few of its members, lying entirely inside $X$,
cover most of any specified packing in $X$. The word \emph{global} matters.
The algorithm knows neither $X$ nor the packing when it constructs the list.

\subsection{The cost of looking outside the region}
Place weight $w(R)$ at each of the four corners of every input rectangle
$R$. Write $\nu$ for this point measure, so $\nu(\mathbb R^2)=4W$.
For any box $Q$ write $5Q$ for its concentric enlargement by a factor
of five in both directions. Define
\[
  \mu(X)=\nu\left(\bigcup_{\substack{Q\subseteq X\\
                 \text{both side lengths at least }1}} 5Q\right).
\]
The algorithm never needs to compute $\mu(X)$. It serves to bound
errors incurred when we know a point in $Q$ and rough side lengths
but do not yet know the whole box.

\begin{lemma}\label{overlap}
Put $L=1+\ceil{\log(16n+8)}$ and $C_n=576 L^2$. For any collection of
masks $X$ inside the frame with disjoint interiors,
$\sum_X\mu(X)\le C_n W$.
\end{lemma}
\begin{proof}
Fix a corner $z$ and choose one witnessing box $Q$ for each mask
whose union of enlargements contains $z$. Group these boxes by their
side lengths in $[s,2s)$ and $[t,2t)$ for powers of two $s,t$.
In one group each box has area at least $st$. Its center differs from
$z$ by less than $5s,5t$ in the two coordinates. Thus every point
of $Q$ differs from $z$ by less than $6s,6t$.
The boxes have disjoint interiors, so the common enclosing box of area
$144st$ contains at most $144$ of them. Sum over at most $L^2$ groups
and all corners, with their weights.
\end{proof}

For a box $D'$ and $0<\lambda<1$ we will use a small grid derived from
$\nu$ restricted to $D'$. On each axis scan the distinct coordinates
of this restricted measure in order, accumulating their masses. Whenever
the sum first exceeds $\lambda\nu(D')$, retain the current coordinate
and restart at zero. Denote the two sets of retained coordinates by
$G_x(D')$ and $G_y(D')$. If $\nu(D')=0$ both are empty.
There are at most $1/\lambda$ retained coordinates per axis, and
any interval missing them has projected mass at most $\lambda\nu(D')$.
In particular, any product of intervals within $D'$ with mass greater
than $\lambda\nu(D')$ contains a point in $G_x(D')\times G_y(D')$.
The two coordinates can come from different corners.

\subsection{Why one starting point suffices for a connected group}
Take a packing $S\subseteq\R(X)$. The lines of $X$ form a Cartesian
grid. Record the columns containing the left and right sides of $R\in S$
and the rows containing its bottom and top sides. Call the resulting
four indices its \emph{type} $\sigma$. There are at most $h=a^4$ types.
Write $Q_\sigma$ for the closed box of all the cells between and
including those two columns and those two rows.

Every cell of $Q_\sigma$ meets the interior of a rectangle of type
$\sigma$, so its closure is in $X$. Thus $Q_\sigma\subseteq X$.
All four extreme cells of this box contain the corresponding corners
of every member of the type. Some of these cells can coincide.
Both side lengths of the box are at least one by the spacing in
Lemma~\ref{balance}.

\begin{lemma}[Overlapping boxes]\label{corner}
If $Q_\sigma$ and $Q_\rho$ have overlapping interiors, at least one
extreme cell of one lies in the other.
\end{lemma}
\begin{proof}
The two products of index intervals share a cell. If an endpoint of
the column interval of $\sigma$ lies in that of $\rho$ and an endpoint
of its row interval also lies in that of $\rho$, the claim follows.
Otherwise in one axis the interval of $\rho$ is strictly between the
endpoints of that of $\sigma$. If the reverse test also fails, in
the other axis the interval of $\sigma$ is strictly between the
endpoints of that of $\rho$. These containments on the cell indices
force every actual rectangle of either type to intersect every
rectangle of the other type. This contradicts the packing property.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.82cm,y=0.70cm,font=\small]
\fill[jade!13] (0,0) rectangle (5,2);
\fill[blue!12] (3,1) rectangle (6,4);
\fill[rust!25] (3,1) rectangle (4,2);
\draw[step=1,gray!60,thin] (0,0) grid (6,4);
\draw[jade,thick] (0,0) rectangle (5,2);
\draw[blue,thick] (3,1) rectangle (6,4);
\draw[fill=jade!35,draw=jade] (.4,.4) rectangle (4.7,1.19);
\draw[fill=blue!30,draw=blue] (3.15,1.63) rectangle (5.6,3.54);
\fill[rust] (3.15,1.63) circle (2.6pt);
\node[jade] at (1,2.38) {$Q_\sigma$};
\node[blue] at (4.5,4.38) {$Q_\rho$};
\node at (3,-.56) {A shared extreme cell};
\begin{scope}[xshift=7.1cm]
\fill[jade!13] (0,1) rectangle (5,3);
\fill[blue!12] (2,0) rectangle (3,4);
\draw[step=1,gray!60,thin] (0,0) grid (5,4);
\draw[jade,thick] (0,1) rectangle (5,3);
\draw[blue,thick] (2,0) rectangle (3,4);
\draw[fill=jade!35,draw=jade] (.3,1.6) rectangle (4.7,2.2);
\draw[fill=blue!30,draw=blue] (2.2,.25) rectangle (2.8,3.75);
\fill[rust!75] (2.2,1.6) rectangle (2.8,2.2);
\node at (2.5,-.56) {A forced intersection};
\end{scope}
\end{tikzpicture}
\caption{The outer boxes use whole cells. On the left the marked corner
of a packed rectangle is in both boxes. A grid point anywhere in its
cell can start the next search. On the right the two types cannot occur
in one packing.}\label{overfig}
\end{figure}

\begin{lemma}[One list for all node masks]\label{list}
Given $a,\lambda$, one can construct a list $\M$, including the frame,
of at most
\[
             O(n)\bigl(C h L/\lambda\bigr)^{O(h)}
\]
masks, each a union of at most $h$ boxes on at most $b=2h$ lines per axis. The construction time
is bounded by the same expression times a polynomial in the input size
and $h$. For every mask $X$ inside the frame on at most $a$ lines per axis with the
spacing of Lemma~\ref{balance} and \emph{every} packing $S$ in $X$,
there exist at most $h$ members $P_j$ of $\M$ that lie in $X$, have pairwise
disjoint interiors and satisfy
\[
                  \sum_j w(S\cap\R(P_j))\ \ge\
                     w(S)-4h\lambda\mu(X).
\]

\end{lemma}

\begin{proof}
\emph{List construction.}
Start with any of the $4n$ input corners. In one step with current point
$z$, form a box $D'$ centered at $z$ with horizontal and vertical radii
chosen independently from $1,2,\ldots,2^{L-1}$, using only powers of two.
Compute the two sets of retained coordinates of $D'$. Choose two of
the retained $x$ coordinates $l\le u$, with repetition allowed, and
two retained $y$ coordinates $v\le t$. Store the box
\[
                        [l-1,u+1]\times[v-1,t+1].
\]
The next point can be any grid point in the product of the retained
coordinate sets of \emph{one} earlier step, including the current step.
Try every choice for at most $h$ steps. Insert in $\M$ the union of
the stored boxes after each nonempty sequence. Insert the frame separately.

Each box is taken from a grid that depends on the earlier choices.
A step has at most $L^2$ choices for the radii, $\lambda^{-4}$ choices
of box and $h\lambda^{-2}$ choices of the next point. A union uses at most
$2h$ supports per axis. Scanning the input to compute a grid takes polynomial
time. These facts give the bounds in the lemma.

\emph{Finding a sequence in the list.}
Call a type significant if its members in $S$ have total weight
greater than $\lambda\mu(X)$. Join significant types when their boxes
have overlapping interiors. We use one list member for each connected
component. In each component, start with a corner of an actual rectangle
of its first type. Process the types in an order in which every later
type has an earlier neighbor.

Suppose we have a point $z\in Q_\sigma$. Choose each radius to be the
smallest power of two at least the corresponding side length of
$Q_\sigma$. Even when $z$ is close to a corner we get
\[
          Q_\sigma\subseteq D'\subseteq 5Q_\sigma,
          \qquad \nu(D')\le\mu(X).
\]
The second inclusion holds because each radius is less than twice the
side length and the center displacement is at most half the side length.

For any neighbor $\rho$ the overlap contains an extreme cell of one
of the two boxes by Lemma~\ref{corner}. This cell contains a corner
of every member of that significant type. Its mass exceeds
$\lambda\mu(X)\ge\lambda\nu(D')$, so a retained grid point lies in
that cell. This furnishes a permissible starting point in $Q_\rho$.
The construction can return to this grid even after several other steps.

\emph{Choosing inner boxes.}
Take $l,u$ to be the first and last retained $x$ coordinates in the
horizontal projection of $Q_\sigma$. Define $v,t$ in the same way.
These coordinates exist by significance. Each is an input endpoint
coordinate, hence at least two from the corresponding outer supports.
The stored box therefore lies inside $Q_\sigma$.
A rectangle of this type failing strict containment has an endpoint
before the first retained coordinate or after the last in at least
one of the two projections. The relevant four intervals in those
projections have no retained coordinate. Each has projected mass at
most $\lambda\nu(D')$. All corners of the type belong to $D'$.
The weight lost for this type is at most $4\lambda\mu(X)$.

Unions from different components have disjoint interiors, since
the boxes of different components do. Each omitted type costs at most
$\lambda\mu(X)$, and each processed type at most $4\lambda\mu(X)$.
There are at most $h$ types in total.
\end{proof}

\section{Combining stored solutions}\label{combine}
We have obtained individual masks from a small list, but a node may
require many of them. A direct search over all tuples could cost $n^h$.
Instead, fix an output mask $P$ and describe the relative positions
of the incoming masks only to the precision needed for candidates in $P$.

\begin{lemma}[Combining stored answers]\label{lem:cover-combine}
Suppose that an actual packing $S_Q\subseteq\mathcal R(Q)$ is stored
for each $Q\in\mathcal M$. Fix $P\in\mathcal M$, an integer $r\ge1$ and
$0<\delta<1$. One can find a packing $T_P$ in $P$ such that, simultaneously
for all lists $Q_1,\ldots,Q_s$ of at most $r$ regions in $\mathcal M$
with pairwise disjoint interiors,
\[
 w(T_P)\ \ge\ \sum_{i=1}^s w(S_{Q_i}\cap\mathcal R(P))
                   -r\delta W(P).
\]
The deterministic time is polynomial in the input and the explicit
list size, multiplied by $(2rb/\delta)^{O(rb)}$.
The $Q_i$ need not be contained in $P$.
\end{lemma}
\begin{proof}
If $W(P)=0$ return the empty packing. Otherwise on each axis give both
endpoints of each member of $\mathcal R(P)$ its weight, summing at
coincidences. Make each coordinate of mass greater than
$\delta W(P)/(2b)$ a singleton block. Between these singletons greedily
form maximal consecutive blocks of at most this mass. There are
$O(b/\delta)$ blocks by pairing consecutive light blocks in each run.
Take each block's closed span and also each complementary gap as separate
positions. In each position reserve $rb$ distinct rational coordinates
or just the coordinate itself in a singleton.

Try every tuple of at most $r$ auxiliary masks $A_i$ on these
coordinates with disjoint interiors. Specify each as a union of at
most $h$ boxes by listing the four coordinates of each box.
There are $O(rb^2/\delta)$ available coordinates per axis, so
the total number of trials is $(2rb/\delta)^{O(rb)}$ since $b=2h$.
This count uses the box representation from Lemma~\ref{list}.
Allowing arbitrary subsets of grid cells would make the count larger.
For each position $i$ independently take the
heaviest $S_Q\cap\mathcal R(P)\cap\mathcal R(A_i)$ over the full list
$Q\in\mathcal M$. Keep the best union. Every union is feasible.

For the specified $Q_i$ move all the lines of their generating boxes simultaneously to reserved
coordinates in the same position, preserving strict order and equalities
on each axis. This is possible since there are at most $rb$ distinct
lines per axis. The moved masks still have disjoint interiors, by
applying the same increasing coordinate changes to all of them.
Consider only $R\in\R(P)$, since the score ignores all other
rectangles. Containment of $R$ in the $i$th mask can change only
if $R$ has an endpoint in a nonsingleton block used by one of its lines. There are
at most $2b$ such blocks, of total mass at most $\delta W(P)$.
Indeed, if the endpoint comparisons with the supports are unchanged,
the old and new supports can be matched on each axis by an increasing
map fixing the two endpoints of the rectangle. This also covers holes
and equality with a support. The original answer $S_{Q_i}$ after
restriction is among the choices
for position $i$. This proves the claim.
\end{proof}

\paragraph{An example of the combination.}
Suppose two adjacent child masks use a common vertical boundary. Moving
it to a reserved coordinate may invalidate some rectangles at that
boundary. All other retained rectangles are still available on their
own side. The algorithm tries the two adjusted sides together and then
chooses an answer for each side independently. It can take these answers
from two overlapping original masks, or even from the same original mask,
because each answer is first restricted to its own adjusted side.

\section{Accuracy and running time}\label{analysis}
\begin{proof}[Proof of Theorem~\ref{transfer}]
Use the parameters and rounds of Section~\ref{algorithm}.
For the analysis, balance a tree attaining $V_B$. At a node $X$ define
$e(X)=4h\lambda\mu(X)+r\delta W(X)$. We claim that at round $j$,
for each node $X$ of height at most $j$, there is a choice of at most
$h$ interior-disjoint list masks in $X$ whose stored total weight
is at least the assigned weight below $X$ minus the sum of $e(Y)$
over its subtree. A leaf follows from Lemma~\ref{list} on one rectangle
and the singleton choices. Values can only increase.

At an internal node take all the masks guaranteed for its children
at the preceding round. These at most $r$ masks have disjoint interiors.
Their \emph{actual stored packings} form a packing $S$ in $X$.
Apply Lemma~\ref{list} to $S$ to obtain $P_1,\ldots,P_s$, with $s\le h$.
For each $P_i$ use Lemma~\ref{lem:cover-combine} with the same list
of child masks. Summing over the $P_i$ gives at least
\[
    \sum_{i=1}^s w(S\cap\R(P_i))-r\delta\sum_{i=1}^s W(P_i)
               \ \ge\ w(S)-e(X),
\]
since $\sum_i W(P_i)\le W(X)$. The stored answers stay in the respective
$P_i$ and thus combine. This proves the claim. At the root one can use
the frame itself in place of the sublist, also when the root is a leaf.

The order of choices is important. We obtained the parent masks after
seeing the concrete child answers. A guarantee only for subsets of the
original optimal packing would leave a gap in this induction.

At a fixed depth, the masks of the balanced tree have disjoint interiors.
Consequently their $W(X)$ sum to at most $W$, while Lemma~\ref{overlap}
bounds the sum of their $\mu(X)$ by $C_nW$. The total error is at most
\[
           (D_0+1)(4h\lambda C_n+r\delta)W=\xi W .
\]

For the time bound, $h,b=O(B^4)$, $r=O(B^5)$ and $D_0=O(L)$.
Both $1/\lambda$ and $1/\delta$ are polynomial in $B,L,1/\xi$.
Lemma~\ref{list} contributes exponent $O(h)$, while the
enumeration in Lemma~\ref{lem:cover-combine} contributes
$O(rb)=O(B^9)$. The scans of the stored packings take a fixed
polynomial in the list size and input length. Thus the total time is
$(2BL/\xi)^{O(B^9)} |I|^{O(1)}$. To remove $L$, observe that for
$c\ge1$ the maximum of $x^c2^{-x}$ on $x\ge0$ is
$(c/(e\ln 2))^c$. Hence $L^c\le (C c)^c n$ for an absolute $C$.
With $c=O(B^9)$ this gives precisely the parameter dependence
claimed in the theorem.

For bit complexity, all evaluated weights are sums of input weights
or small integer multiples of such sums. Multiplying by the product
of input denominators requires only the sum of their bit lengths.
The dyadic radii are $O(n)$, and reserved coordinates may be equally
spaced with denominator $rb+1$ in a bounded gap or block. In an
unbounded gap use successive integers beyond the extreme endpoint.
Round each reciprocal precision upward to a power of two if desired.
All coordinate and weight operations have polynomial bit cost in
$|I|$ and the parameter encodings. List indices and table addresses
use $O(\log |I|)+O(B^9)\log(2BL/\xi)$ bits. Even polynomial
overhead in this latter length is absorbed by the stated time bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemma~\ref{half} and work on its residual. Choose
$B=2^{cp}$ as in Lemma~\ref{bridge}, increasing the fixed integer
$c$ if necessary to ensure $B\ge4$. For $\xi=1/(4p)$ the packing
$S$ from Theorem~\ref{transfer} satisfies
\[
  \OPT-w(S)\le \OPT-V_B+\xi W
      \le \frac{3\OPT}{100p}+\frac{W}{4p}\le\frac{W}{2p}.
\]
This proves the claimed ratio by Lemma~\ref{half}. More precisely,
$\OPT(H)\le\tau(H)$ and $w(H)\le2\tau(H)$ give
\[
  w(C)-\tau \le \frac{3\OPT(H)}{100p}+\frac{w(H)}{4p}
              \le \frac{53}{100p}\,\tau(H).
\]
We use the simpler guarantee $1+1/p$ throughout the paper.
The parameter factor in
the running time has logarithm $O(B^9\log(8Bp))=2^{O(p)}$.
Writing $B$ requires $O(p)$ bits, also within this bound.
\end{proof}

\section{A faster algorithm for small degeneracy}\label{sparse}
Here we use the intersection graph of the entire residual family.
Write $D=d+1$ and, locally in this section, $L_*=1+\ceil{\log n}$.
A \emph{tree decomposition}
is a tree of vertex sets called bags. Every vertex occurs in a nonempty connected
set of bags and the two ends of each edge occur together in some bag. The width
is the largest bag size minus one.

\begin{theorem}\label{treedeg}
For every integer $p\ge2$, a deterministic polynomial-time algorithm finds
a set $Z$ of weight at most $W/(2p)$ together with a tree decomposition of
$G-Z$ of width
\[
                      O\bigl(p^2D (1+\log L_*)^3\bigr).
\]
\end{theorem}

By optimizing exactly on the graph left after the deletion we
can afford to put all of $Z$ in the cover. The challenge is to
control the weight lost over the entire recursion.

\paragraph{Idea of the construction.}
Order the rectangles so that each has at most $d$ later neighbors.
A separator with vertex costs $c_v$ is affordable when the sum of
the squares of costs and the sum of $c_uc_v$ over edges are both small.
We prove this by making copies of rectangles, including a proof of
the separator used for the copies. Each vertex receives a fixed number
whose square accounts for the products of its weight with the weights
of its earlier neighbors. Cauchy--Schwarz bounds the sum of these
numbers by $\sqrt{2D}\,W$. We set aside the vertices with the largest
numbers at each step.
These vertices must still occur in bags farther down the
tree. If we balance their number at every step, a second error term may be
paid too often. If we never balance it, their number grows in proportion to
$\log n$. Instead we keep $O(1+\log\log n)$ lists. We process the first every
other step, the second every fourth step and so on. The vertices
of a list with most incident weight move to the next list. The total
expense can be bounded because each edge is charged at most once
at a given list index while its earlier end is still current.

\subsection{A separator with vertex costs and edge products}\label{weighted}
This subsection uses no degree bound. The classical separator
theorem of Lipton and Tarjan~\cite{LT} gives the square-root scale
for planar graphs. Here we also need the separator itself to have
few connected components. This lets us detect rectangles enclosing
a whole component even when no rectangle boundary crosses it.
We first prove the planar statement, then pass to rectangles and
finally introduce vertex costs by making copies.

\begin{lemma}[A plane separator in few pieces]\label{plane}
Let a simple triangulation of the sphere have $r\ge3$ vertices carrying
nonnegative rational masses. In polynomial time one can find a set
of at most $16\sqrt r$ vertices inducing at most seven connected components,
after whose removal all components have at most half the total mass.
\end{lemma}
\begin{proof}
If the total mass is zero, take the empty separator. Otherwise the
proof has three steps. We find a band of levels, construct a
balanced separator from three paths, and shorten those paths.

\smallskip\noindent\emph{Step 1. Two small boundary levels.}
Take breadth-first levels $L_i$ from a
root, starting at level zero. Empty levels beyond the last are allowed.
Write $T_{>i}$ for the graph induced by the vertices of levels greater
than $i$. For a component $C$ of $T_{>i}$ with $i\ge0$, its outside
neighbors form a connected subset of $L_i$. In fact the complement of
$C$ is connected, since all other components attach to the connected
lower levels. The edge cut of $C$ is therefore minimal. Its dual is
a cycle, allowing a pair of parallel edges. To see this, each face
uses zero or two edges of the cut. The resulting dual cycles cannot
number more than one, as each dual cycle separates the ends of the
primal edges it crosses and thus already gives an edge cut. Consecutive
cut edges in a triangular face have equal or adjacent ends outside $C$.
Traversing the cycle proves the assertion.

Let $q=\lceil\sqrt r\rceil$ and let $\ell$ be the largest index for
which a component on levels at least $\ell$ has more than half the
total mass. Take $a$ in $[\ell-q,\ell-1]$ with $|L_a|\le q$ if
$\ell\ge q$, and put $a=-1$ otherwise. Take $b$ in
$[\ell,\ell+q-1]$ with $|L_b|\le q$. These choices follow by counting
the vertices on $q$ successive levels. Write $C$ for the heavy component
of $T_{>a}$. If $a=-1$ this is the whole graph. Call the components
of $T_{>b}$ contained in $C$ the deep components.

\smallskip\noindent\emph{Step 2. Three paths giving balance.}
Construct a spanning tree rooted at the original root. On the exterior
of $C$, if nonempty, use any spanning tree there. For each nonroot
vertex in $C$ of level at most $b$ take an edge to a predecessor one
level lower. This stays in $C$ until reaching the lower boundary.
On each deep component use any spanning tree and attach it by a single
edge to a neighbor on level $b$. These choices give a spanning tree
because the predecessor paths lead to the root or to the connected
exterior, and the deep components attach as subtrees.

The duals of edges outside the tree form a tree on the faces.
They connect the faces because the complement of an embedded tree on
the sphere is connected, and Euler's formula gives the edge count.
Assign each vertex mass to one incident face and take a centroid face
of the dual tree, so each component after its removal has mass at
most half. Such a face is found by moving toward a component of more
than half the total mass while one exists. Select the three primal
tree paths from the root to the corners of this face.

These paths separate the graph as required. For a surviving vertex
$x$, neither $x$ nor any of its descendants is incident with the
chosen face. All faces around $x$ lie in a single component of the dual
tree minus that face. Across a nontree edge this is immediate. For an
incident tree edge consider the cut below it. The cut is minimal since
both sides are connected in the tree. Its dual cycle goes through just
one edge outside the dual tree, the dual of the tree edge itself.
All faces on the cycle are incident with the subtree below that edge,
hence unchosen. The rest of the cycle joins the two faces as desired.
Adjacent surviving vertices have a common incident face, proving balance.

\smallskip\noindent\emph{Step 3. Shortening the paths without losing balance.}
Keep only the parts of the three paths
inside $C$ on levels at most $b$. Add all outside neighbors of $C$,
and all outside neighbors of each deep component visited by a path.
At most three deep components are visited, since a root path enters
one only as a final segment. The new separator isolates the exterior
of $C$ and the visited deep components, each of mass at most half.
Any other remaining component avoids the three original paths, so the
same balance bound holds. The retained path parts are at most three
connected segments of at most $b-a\le2q$ vertices each. The additions
are at most four connected sets by the level observation. Their union
has size at most $2q$, since they lie on the two chosen levels
(with no exterior when $a=-1$). The total size is at most
$8q\le16\sqrt r$. All steps are polynomial.
\end{proof}

\begin{lemma}[Rectangles with arbitrary masses]\label{unweighted}
For $N\ge1$ rectangles with $M$ intersecting pairs and nonnegative
rational masses, one can in polynomial time remove at most
$128\sqrt{N+M}$ rectangles so that each remaining component has at
most half the total mass.
\end{lemma}
\begin{proof}
Rank all endpoints on each axis, placing starts before ends at a tie
and using indices to resolve further ties. Every rectangle now has
positive area, all endpoint coordinates on an axis are distinct,
and the intersection graph is unchanged. The plane arrangement of
the boundaries has at most $4N+4M$ vertices, counting corners and
boundary intersections. Each vertex is on at most two boundaries.
Augment it to a triangulation without new vertices and put the mass
of each rectangle at one of its corners. For the augmentation, join
components through faces. At a cut vertex join consecutive neighbors
from different components after its removal. Once faces are bounded by
cycles, any face of length at least four has a missing diagonal since
two alternating diagonals could not both already be drawn outside the face.

Take the set $S$ of Lemma~\ref{plane}. Remove all rectangles with
a boundary incident with a vertex in $S$. Also choose one vertex
per connected component of the graph induced by $S$ and remove every
rectangle containing one of these chosen vertices. Each chosen vertex
lies in at most $\sqrt{2(N+M)}$ rectangles, since these form a clique.
The number removed is at most
\[
            2\cdot16\sqrt{4N+4M}+7\sqrt{2(N+M)}
             \le128\sqrt{N+M}.
\]

Every surviving rectangle avoids all vertices of $S$. Indeed, if it
contained one, membership in its interior would be constant along
edges of the induced graph on $S$ starting in its interior. No edge
of the triangulation can pass through its boundary without meeting
a boundary vertex at an end. The chosen vertex of that component
would then also lie inside. Within a surviving rectangle the
triangulation vertices are connected by edges inside it, since
its boundary is a cycle of the triangulation and the closed interior
is triangulated. Intersecting rectangles share such a vertex, either
at a boundary intersection or at a corner in the case of containment.
Consequently all corner masses of any one component of the remaining
intersection graph lie in one component of the triangulation minus $S$.
This proves the assertion, including the case of nested rectangles.
\end{proof}

\begin{lemma}[Weighted separation]\label{sep}
Let a rectangle graph with its representation be given, with nonnegative
rational masses and nonnegative rational costs $c_v$ satisfying
\[
             \sum_v c_v^2+\sum_{uv\in E}c_uc_v\le32 .
\]
In polynomial time one can remove vertices of cost at most $K=2^{18}$
so that every component left has at most $1/32$ of the total mass.
\end{lemma}
\begin{proof}
An empty graph needs no separator. For a nonempty graph replace
rectangle $v$ by $b_v=\max\{1,\lceil n^2 c_v\rceil\}$ identical
copies, dividing its mass equally among them. This is a polynomial
construction since $c_v<6$. For the new number $N$ of rectangles
and number $M$ of intersecting pairs,
\begin{align*}
 N+M&\le\sum_v b_v^2+\sum_{uv\in E}b_ub_v\\
 &\le n^4\left(\sum_v(c_v+n^{-2})^2+
             \sum_{uv\in E}(c_u+n^{-2})(c_v+n^{-2})\right)
 \le64 n^4 .
\end{align*}
For the last bound, the extra linear terms are at most
$6n(n+1)/n^2\le12$ and the constant terms at most one.

Apply Lemma~\ref{unweighted} recursively to individual components,
stopping whenever the mass at a call is at most $1/64$ of the original
total. There are at most six levels of calls and at most $64$ calls
at each level that need a separator, by halving and disjointness.
For the calls on individual components, at each level the sum of
the values $N_i+M_i$ is at most $N+M$. Cauchy--Schwarz bounds the
sum of their square roots by $8\sqrt{N+M}$. All six levels therefore
remove at most $6\cdot128\cdot8\sqrt{N+M}$ copies.

Remove an original vertex if at least half its copies were removed.
Its cost is at most twice its number of removed copies divided by
$n^2$, so the total cost is at most
$2\cdot6\cdot128\cdot8\cdot8=98\,304<2^{18}=K$.
All the remaining copies of each retained original form a clique,
and the copies of adjacent originals are completely joined. A component
of the retained originals therefore has at least half its mass represented
in one component of the remaining copies. That component has mass at
most $1/64$ of the original total, giving the required $1/32$.
\end{proof}

\subsection{Weights for the recursion}\label{repr}
We first control how much a sequence of separators can cost. We
cap the weights because we can keep a few large vertices in a bag.
The next estimate is a form of the capped norm bound
in~\cite[Lemma~4.4]{J}.

\paragraph{A sum of truncated weights.}
Let $m_v$ be fixed nonnegative numbers on a finite set and $\rho\ge1$ an integer.
On a subset $X$ let $m_{\rho}(X)$ be its $\rho$th largest number, zero if $|X|<\rho$.
Define
\[
 N(X)^2=\sum_{v\in X}\min\{m_v,m_{\rho}(X)\}^2,\qquad
 \nu_X(v)=\frac{\min\{m_v,m_{\rho}(X)\}^2}{N(X)^2}
\]
when $N(X)>0$, with $\nu_X=0$ otherwise.

\begin{lemma}[Sum over a tree]\label{cap}
Suppose children have disjoint subsets of their parent's set $X$, each of
$\nu_X$-mass at most $1/4$. Over this tree,
$\sum_X N(X)\le 4\sum_v m_v/\sqrt \rho$.
\end{lemma}
\begin{proof}
For a child $Y$ the cap cannot increase. If $N(X)>0$, then
\[
 N(Y)^2 \le \sum_{v\in Y}\min\{m_v,m_{\rho}(X)\}^2
       = N(X)^2\nu_X(Y)\le N(X)^2/4 .
\]
When $N(X)=0$, all descendant norms vanish too.
 Charge $N(X)$ to its vertices in proportion to $\nu_X$.
For any one vertex the charge on its path is at most
$\min\{m_v^2/N(X), N(X)/\rho\}$ at a positive norm, using
$\rho m_{\rho}(X)^2\le N(X)^2$. Sum the first bound until the norm drops below
$\sqrt \rho\,m_v$ and the second afterwards. Each geometric sum is at most
$2m_v/\sqrt \rho$. The conclusion follows by addition.
\end{proof}

\paragraph{A fixed charge for each product.}
Repeatedly take a vertex of minimum degree in the remaining graph to obtain
an order $\prec$ with at most $d$ later neighbors per vertex. The largest
number of later neighbors encountered is exactly $d$. Orient every edge
from its earlier end to its later end. Define the fixed nonnegative numbers
\[
       m_u^2=D w_u^2+w_u\sum_{v\to u}w_v.
\]
By Cauchy--Schwarz,
\[
 \sum_u m_u\le
 \sqrt{\sum_u w_u}\,
 \sqrt{\sum_u\left(D w_u+\sum_{v\to u}w_v\right)}
         \le\sqrt{2D}\,W.
\]
The weights defining the norm in Lemma~\ref{cap} are these $m_u$ throughout
the computation, even after some vertices have left a subproblem.
The squares are rational. Sorting the squares and using the squared
norm suffices, so no sum of arbitrary square roots has to be evaluated.

\subsection{Keeping several lists of active vertices}
Remove zero-weight vertices at the outset and include them in the deleted
set. If none remain we are done. Set
\[
 \rho=(64Kp)^2D,\quad \ell=1+\lfloor\log L_*\rfloor,\quad
 M=(512Kp\ell)^2D,\quad \sigma=M/16.
\]
We may return a single bag if the available width already covers the
input. A node has a nonempty set $X$ of current vertices and disjoint
lists $A_1,\ldots,A_{\ell+1}$ of active vertices outside $X$. Write
$A=\bigcup_j A_j$. An active vertex already belongs to a bag above this node.
Each list will have at most $M$ vertices. At the root all vertices are
current and all lists empty. When $|X|\le \rho$, use $A\cup X$ as a leaf bag.

\paragraph{Which list to process.}
Give the root step number $t=1$ and increase it by one at every descent.
At internal step $t$ process just list $j=1+v_2(t)$, where $v_2(t)$ is the
largest integer $r$ with $2^r$ dividing $t$. We will show that the current count more than
halves, so $t\le L_*$ and $j\le \ell$. Pass all unprocessed lists on unchanged, subject
to the additions specified below.

\paragraph{What the lists remember.}
An edge can have one end in an earlier bag and its other end still
current. Its earlier bag must stay connected to a later bag that
covers this edge. Carrying every such vertex forever can make bags
too large. To control this growth we periodically reduce one list,
passing its most expensive entries to a list processed less often.

There are $\ell+1$ lists. Only the first $\ell$ can be
processed. We use $M$ for the capacity of a list and $\sigma$ for the
largest number of vertices moved at one step. The number $\rho$ is
the cap rank in Lemma~\ref{cap}. We will use the identities
\[
                  \frac{\rho}{M}=\frac{1}{64\ell^2},
       \qquad \frac{\sigma}{M}=\frac{1}{16}.
\]
\paragraph{Example of the schedule.}
When the branch has at least eight internal steps, the first eight
list choices and the destinations of the moved vertices are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Step $t$ & 1&2&3&4&5&6&7&8\\
\midrule
List processed &1&2&1&3&1&2&1&4\\
Destination &2&3&2&4&2&3&2&5\\
\bottomrule
\end{tabular}
\end{center}
List 2 is processed at steps 2 and 6. Between them it can receive
entries only at steps 3 and 5, at most $2\sigma$ in total.
This is the reason for the factor two in the capacity estimate below.

\paragraph{Moving the vertices with the most incident weight.}
Put the $\rho$ current vertices with largest $m_u$ in $H_X$, breaking ties
by index. For $u\in A_j$ form the number
\[
       g_u=\sum_{v\in X:\,v\to u} w_v.
\]
Let $T$ consist of the first $\sigma$ vertices of $A_j$ in decreasing order
of $g_u$, or all of them if the list is shorter. Move $T$ to list
$j+1$ in every child. Write $A'=A_j\setminus T$ and
$G_t=\sum_{u\in T}g_u$, where the subscript refers to the current
node on its branch. Then
\begin{equation}\label{gsum}
                \sum_{u\in A'}g_u\le M G_t/\sigma=16G_t.
\end{equation}
Indeed, if $A'$ is nonempty each of its entries has value at most
the average in $T$. We will bound the total of $G_t$ directly.

\paragraph{The two kinds of edges to the active list.}
Put $Y_0=(X\setminus H_X)\cup A'$. For every $u\in X\setminus H_X$
let $s_u$ count the vertices $v\in A'$ with $v\to u$.
Clearly $\sum_{u\in X\setminus H_X}s_u\le dM$. Set aside the additional
current vertices
\[
                    J=\{u\in X\setminus H_X:s_u>32D\}.
\]
This set has size at most $M/32$. All of $J$ will enter list $j$ in
each child. The bag at this node is $A\cup H_X\cup J$. On
$Y=Y_0\setminus J$ we have two useful inequalities,
\begin{align}
  \sum_{v\in X\cap Y}\ \sum_{\substack{u\in A'\\v\to u}}w_v
     &\le16G_t,\label{ca}\\
  \sum_{u\in X\cap Y}\ \sum_{\substack{v\in A'\\v\to u}}w_u
     &\le \sqrt{32DM}\,N(X).\label{ac}
\end{align}
The first follows from~\eqref{gsum}. For the second, removing
$J$ ensures
\[
  \sum_{u\in X\cap Y}s_u^2 \le 32D\sum_{u\in X\cap Y}s_u
                \le 32D\,dM\le 32D^2M .
\]
Every internal edge product occurs in the charge at its later
endpoint. Thus the definition of $m_u$ gives
\begin{equation}\label{cc}
 D\sum_{u\in X\cap Y} w_u^2+
 \sum_{uv\in E(G[X\cap Y])}w_u w_v
       \le\sum_{u\in X\setminus H_X}m_u^2\le N(X)^2 .
\end{equation}
Here the last inequality holds because the $\rho$ largest entries
are in $H_X$. For the mixed edges, Cauchy--Schwarz gives
\[
 \sum_{u\in X\cap Y}s_u w_u \le
 \sqrt{32D^2 M}\,\frac{N(X)}{\sqrt D}
 =\sqrt{32DM}\,N(X),
\]
which is~\eqref{ac}.

\paragraph{The weighted separator.}
Work on the rectangle graph induced by $Y$. Give a current vertex
mass $1/|X|+\nu_X(v)$ and an active one mass $1/M$. The total is
at most three. Choose a rational $\widehat N\in[N(X),2N(X)]$
by rounding up to a power of two, using comparisons of squares.
The norm is positive because $|X|>\rho$ and we discarded zero weights.
Put
\[
 R=\widehat N+\frac{G_t}{\sqrt{DM}},\qquad
 c_v=\begin{cases}
           w_v/R & \text{if }v\in X\cap Y,\\
           1/\sqrt{DM} & \text{if }v\in A'.
        \end{cases}
\]
The number $\sqrt{DM}=512Kp\ell D$ is an integer. In the hypothesis
of Lemma~\ref{sep}, the current squares and products together give
at most one by~\eqref{cc}. The active squares and products give
at most one since $G[A']$ has at most $dM$ edges. By~\eqref{ca}
and~\eqref{ac}, the mixed products give at most
\[
                  \frac{16G_t+\sqrt{32DM}\,N(X)}{R\sqrt{DM}}
                      \le16+\sqrt{32}.
\]
The sum is at most $32$. Call a vertex hit if it belongs to the
separator given by Lemma~\ref{sep}. Its cost bound gives
\begin{align}
 \sum_{\substack{v\in X\cap Y\\v\ \mathrm{hit}}} w_v
     &\le 2K N(X)+K G_t/\sqrt{DM},\label{lossc}\\
 \bigl|\{v\in A':v\ \mathrm{hit}\}\bigr|
     &\le K\sqrt{DM}\le M/16 .\label{hitc}
\end{align}

\paragraph{Constructing the children.}
Add every hit current vertex to $Z$. For every connected component
of the remaining graph on $Y$ containing an unhit current vertex,
make one child with all such current vertices of that component as
its current set. The ends of an edge between two unhit vertices of
$Y$ necessarily follow the same component. Every child has current
count at most $3|X|/32$ and $\nu_X$-mass at most $3/32$ by the
mass guarantee.

Give every child the following updated lists. Replace $A_j$ by $J$,
all hit active vertices and all unhit active vertices of its component
from $Y$. Add $T$ to list $j+1$ and add $H_X$ to list 1, the latter
after replacement if $j=1$. Leave all other entries alone.
The lists remain disjoint. In particular a formerly current vertex
enters only one list, and a vertex already active can only stay at its
index, move up by one, or cease to occur in that branch.

\paragraph{Checking the capacities.}
We verify the induction that each list at the start of a step
has size at most $M$. The assumption holds at the root. When
list $j$ is processed, its replacement in each child, before
the possible addition of $H_X$, has size at most
\[
  \underbrace{M/32}_{J}+
  \underbrace{M/16}_{\text{hit active vertices}}+
  \underbrace{3M/32}_{\text{unhit active vertices in the component}}
  =3M/16 .
\]
The three estimates follow respectively from the outdegree bound,
\eqref{hitc}, and the mass $1/M$ assigned to each active vertex in
the separator call.
\begin{itemize}
\item List 1 receives at most $\rho$ entries per step and is processed
at every odd step. Its size, counting the addition at the last
processing itself, is at most $3M/16+2\rho\le M$.
\item For $2\le j\le\ell$, list $j$ is processed at odd multiples of
$2^{j-1}$. The gap has length $2^j$ and contains two processings
of $j-1$. There is only one before the first processing of $j$.
Thus list $j$ has at most $3M/16+2\sigma\le M$ entries.
\item The last list receives at most one batch, since
$L_*<2^\ell$ and its only source is list $\ell$.
\end{itemize}
These bounds apply on every branch, including branches that terminate
before the next scheduled processing.

\subsection{Global cost and running time}
\begin{proof}[Proof of Theorem~\ref{treedeg}]
\emph{The bags.} The bag at an internal node contains
$A\cup H_X\cup J$. All child active sets lie in this bag. Every surviving
current vertex either first appears at this node or belongs to exactly
one child's current set. A vertex passed to descendants occurs on the
path to every such occurrence. Edges between vertices of the bag are covered
there. For an edge with a surviving current end outside the bag, the other
end either follows to the same child as a current vertex or is in that
child's active set. Indeed all vertices set aside uniformly are passed
to the child, and for the others this follows from the component rule.
These assertions give both decomposition properties by induction from
the leaf bags. The maximum bag size is at most $(\ell+1)M+\rho+M/32=O(\ell M)$.

\emph{Charge to current vertices.} For the first part of~\eqref{lossc}, use Lemma~\ref{cap} and the fixed
numbers $m_u$ of Section~\ref{repr}. Summing over the construction gives
\[
                  2K\sum_X N(X)\le 8K\sqrt{2D}\, W/\sqrt \rho<W/(4p).
\]
\emph{Charge to edges.} For the second part we use the fact that the list index only increases.
A directed edge $v\to u$ contributes $w_v$ to $G_t$ at a node exactly
when $v$ is current and $u$ moves from the list processed there
to the next one. All nodes at which $v$ is current lie on a single
branch. On that branch $u$ moves at most once from each index.
If $u$ leaves the branch it cannot reappear. Duplicating $u$ on
other branches creates no extra charge on this edge because $v$
is no longer current there. Consequently
\[
          \sum_{\text{internal nodes}}G_t
              \le \ell\sum_{v\to u}w_v\le \ell d W.
\]
Thus the second term of~\eqref{lossc} costs at most
$K\ell dW/\sqrt{DM}\le W/(512p)$.

Substituting $\sqrt{\rho}=64Kp\sqrt D$ and
$\sqrt{DM}=512Kp\ell D$ into the two bounds gives
\[
 w(Z)\le \left(\frac{\sqrt2}{8}+\frac{d}{512D}\right)\frac{W}{p}
       <\frac{W}{2p}
\]
when $W>0$. For $W=0$ the empty residual suffices.
Each internal node sets aside
at least one new vertex, and every leaf still has a current vertex.
One vertex from $H_X$ at each internal node and one from $X$ at each leaf
are distinct witnesses. Thus the tree has at most $n$ nodes. The copies in each separator call have polynomial total size.
All operations are polynomial time,
including the arithmetic with rational weights. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{deg}]
On each bag enumerate the independent subsets and use a table indexed by
these subsets. Count the weight of each included vertex only at its highest
bag. For every child separately take the maximum entry agreeing on the
intersection of the two bags. Add these values and the weights counted
at the current bag. The decomposition properties prove the recurrence by
induction. It finds a maximum weight independent set in $G-Z$ in time
$2^{O(\ell M)}|I|^{O(1)}$, with reconstruction using the maximizing choices.
As a packing in $G$ its weight is at least $\OPT-W/(2p)$. To absorb
the input logarithms put $x=p^2D$. Then
\[
       \ell M=O\bigl(x\log^3(2L_*)\bigr)
             =O\bigl(L_*+x\log^3(2x)\bigr).
\]
For $L_*\le x^2$ use $\log(2L_*)\le2\log(2x)$, and otherwise
use $x\le\sqrt{L_*}$ and $\log^3(2L_*)=O(\sqrt{L_*})$. This proves the
running time with fixed polynomial degree.

Now apply Lemma~\ref{half}. Every induced subgraph has degeneracy
at most $d$, so the bound applies to the residual.
\end{proof}

\subsection{An application to weighted noncrossing rectangles}
We record a weight reduction that will also be useful in the next
section. Write $\omega$ for the clique number, the maximum size of
a pairwise intersecting subfamily.

\begin{lemma}[Reducing clique size]\label{clique}
For an integer $q\ge2$ we can decrease weights in polynomial time
so that the positive-weight subgraph has clique number less than
$q$. The decrease in weight of every packing is at most $W/q$.
\end{lemma}
\begin{proof}
Find $q$ positive-weight rectangles covering a common point, as
long as this is possible. Any clique has a common point. On each
axis the largest start is at most the smallest end by pairwise
intersection. Hence testing all pairs of endpoint coordinates
suffices. Subtract the smallest weight $t$ of the $q$ rectangles
from each of them. The total weight drops by $qt$ and the weight
of any fixed packing drops by at most $t$. At least one positive
weight becomes zero. Summing over at most $n$ iterations proves
the lemma. A common denominator for the input weights suffices.
\end{proof}

\begin{corollary}\label{noncrossing}
Weighted vertex cover of noncrossing rectangles has a deterministic
$(1+1/p)$-approximation in time
$2^{O(p^3\log^3(2p))}|I|^{O(1)}$.
\end{corollary}
\begin{proof}
Use the original coordinates. Every intersecting pair has a corner
of one rectangle in the other. Indeed, if neither rectangle has
such a corner, the endpoints of its projection on some axis both
lie outside the other projection. On that axis it strictly contains
the other projection. For the other rectangle this must happen
on the other axis. The resulting crossing disconnects the difference,
a contradiction. This argument also allows ties.

Apply Lemma~\ref{clique} with $q=4p$ to the residual from
Lemma~\ref{half}. On the positive-weight graph, orient each edge
from a rectangle contributing such a corner. At most $\omega-1$
other rectangles contain any one corner. Thus in every induced
subgraph the average degree is at most $8(\omega-1)$, giving
$d=O(p)$. Use Theorem~\ref{treedeg} with parameter $2p$ and
optimize the reduced packing weights on the remaining graph by
the bag algorithm above. Relative to an original optimum packing,
the clique reduction loses at most $W/(4p)$ and the tree
decomposition costs at most another $W/(4p)$ in reduced weight.
Restoring the original weights can only improve the returned
packing. Lemma~\ref{half} now applies, and the time follows from
the calculation for Theorem~\ref{deg} with $D=O(p)$.
\end{proof}

\section{Weighted vertex cover via matchings across cuts}\label{vc}

We now give a different sufficient condition for faster approximation.
A layout divides the input vertices even when the corresponding
rectangles overlap heavily. The key is to summarize which vertices
of one part are forbidden by a packing in the rest of the graph.

Let $G$ be the rectangle intersection graph, $V$ its vertex set and
$W=w(V)$. A layout is a tree of maximum degree three whose leaves
are the vertices of $G$. An edge of the tree gives a cut $X,V\setminus X$.
For disjoint vertex sets $X,Y$ put
\[
             N_X(Y)=\{v\in X:\text{some }u\in Y
                                      \text{ is adjacent to }v\}.
\]
We distinguish two bounds on the crossing edges, in the terminology
of induced matchings across cuts~\cite{BKR,KKST}.
\begin{enumerate}
\item In the first bound $k$ count the largest number of pairs
$x_jy_j$ with $x_j\in X$, $y_j\notin X$, with no cross edge
$x_jy_l$ for $j\ne l$, and with the $y_j$ independent.
Take the maximum over both directions of every cut. This is
the larger of the two directional bounds at each cut.
The balancing argument below needs a bound in both directions.
Dropping the independence requirement gives the ordinary
mim-width of the supplied layout, an upper bound on $k$.
\item In the second bound $s$ also require the $x_j$ independent.
This is the sim-width of the layout, the largest size of a
crossing matching induced in the original graph.
\end{enumerate}
A decomposition and a numerical upper bound are part of the hypothesis.
Finding an optimal layout is unnecessary.

\begin{theorem}[A layout for weighted cover]\label{cover}
Given a layout with the first bound $k$, one can compute a
$(1+1/p)$ approximation for weighted vertex cover deterministically in
\[
                  2^{O((k+1)\log(2p(k+1)))}|I|^{O(1)} .
\]
Given instead a layout of sim-width at most $s$, the time is
\[
                  2^{O(p^2(s+1)\log(2p(s+1)))} |I|^{O(1)} .
\]
It suffices in both statements to have the layout on the half-integral
residual $H$ of some optimal half-integral solution, after removing a supplied set of weight at most $W_{\rm res}/(8p)$,
where $W_{\rm res}=w(H)$ is measured before this deletion.
The supplied layout identifies its leaves by vertex indices. The
removed vertices are put in the cover.
\end{theorem}

For example, the sim-width condition allows every complete bipartite
graph, with arbitrary side sizes and arbitrary weights. No two
crossing edges of that graph form an induced matching in the
original graph. The algorithm has no dependence on the number
of distinct weight scales.

The proof has three steps. We describe short lists of sets that
cover all vertices forbidden by an outside packing. We use the lists
to merge actual packings. Finally we balance the tree and show
how a bound on $s$ yields a usable bound on $k$.

\subsection{Local lists for incoming neighborhoods}

Suppress degree-two vertices and root the layout at a subdivided tree edge. We first work with
a tree of height $H_0=O(1+\log n)$, in which each node is identified
with its set of leaves $X$. Write $k'$ for a bound in the first
definition for this tree. Take $k'\ge1$. We allow rational
$0<\delta<1$.

\begin{lemma}\label{outside}
In time $(2k'/\delta)^{O(k')}|I|^{O(1)}$ per node one can construct
a family $\mathcal F_X$ of at most $(2k'/\delta)^{O(k')}$ subsets
of $X$ such that, for every independent $Y\subseteq V\setminus X$,
some $F\in\mathcal F_X$ satisfies
\begin{equation}\label{approxN}
            N_X(Y)\subseteq F,\qquad
               w(F\setminus N_X(Y))\le\delta w(X).
\end{equation}
\end{lemma}
\begin{proof}
Take an inclusion-minimal $Y'\subseteq Y$ with $N_X(Y')=N_X(Y)$.
Each member has a distinct private neighbor in $X$, adjacent
to none of the other members of $Y'$. The matching to these
neighbors has independent outside ends and no extra crossing
edges. Thus $|Y'|\le k'$.

For a single outside rectangle $R$, its neighbors in $X$ are the
intersection of four prefixes. They test left endpoint at most
the right endpoint of $R$, right endpoint at least its left endpoint,
and the two corresponding inequalities in the other coordinate.
Use increasing or decreasing orders as appropriate, with all ties
included at the threshold. In each list partition the vertices
consecutively into blocks of weight at most
$\eta w(X)$, where $\eta=\delta/(4k')$, except for heavier
singletons. Form maximal light blocks between these singletons.
There are $O(1/\eta)$ blocks by summing consecutive pairs of
light blocks. Round a prefix up to the end of its block, allowing
the empty prefix. An extra partial block costs at most $\eta w(X)$
since a heavy singleton is always exact. The intersection of the
four rounded prefixes contains the original neighborhood and adds
weight at most $4\eta w(X)$. If $w(X)=0$, use $X$ and the empty set.

Enumerate unions of at most $k'$ such intersections, permitting
the empty union. The witnesses $Y'$ show that this list works.
The four endpoint ranks need not correspond to any input rectangle.
This feature will matter in the merge proof.
\end{proof}

\subsection{Merging when a rounded neighborhood has no witness}

A frequent problem with rounding is that a forbidden set represented
at one cut need not be the neighborhood of an independent set in
a child. We avoid that requirement by keeping actual packings
and evaluating them after removal of a query set.
For $X$ let $\alpha(X)$ denote its maximum packing weight. Our list
$\mathcal R_X$ consists of independent subsets of $X$. We require
that for every independent outside set $Y$,
\begin{equation}\label{ind}
 \max_{R\in\mathcal R_X} w(R\setminus N_X(Y))
            \ \ge\ \alpha(X\setminus N_X(Y))-E_X .
\end{equation}
At a leaf keep its vertex and the empty set, taking $E_X=0$.
At an internal node $X$ with children $A,C$ do the following.
\begin{enumerate}
\item Form a pool of all unions
\[
            (R_A\setminus F_A)\ \cup\ (R_C\setminus F_C)
\]
where $R_A,R_C$ come from the child packing lists and
$F_A,F_C$ from their respective forbidden lists.
Keep only independent unions.
\item For every $F\in\mathcal F_X$, keep a union $R$ in the
pool maximizing $w(R\setminus F)$. This gives $\mathcal R_X$.
The empty packing can always be included.
\end{enumerate}

\begin{lemma}\label{merge}
The lists satisfy~\eqref{ind} with
$E_X=E_A+E_C+2\delta w(X)$ at each internal node.
\end{lemma}
\begin{proof}
Fix an actual independent $Y$ outside $X$ and an optimal packing
$I_A\cup I_C$ in $X\setminus N_X(Y)$. First query the induction
for $A$ with $Y\cup I_C$, an independent set. Take a maximizing
$R_A$ in~\eqref{ind} for this query and choose $F_A$ as
in~\eqref{approxN}. Then
\[
       A'=R_A\setminus F_A,\qquad
       w(A')\ge w(I_A)-E_A-\delta w(A).
\]
In particular $A'$ avoids $Y$ and $I_C$. Now query $C$ with
$Y\cup A'$, again independent. The packing $I_C$ is still
available. We obtain $C'=R_C\setminus F_C$ avoiding $A'$ and
$Y$, of weight at least $w(I_C)-E_C-\delta w(C)$.
Consequently $A'\cup C'$ occurs in the pool and avoids $Y$.
The order of these two queries is important.

Take $F$ for $Y$ at $X$. Removing $F$ from this particular union
costs at most $\delta w(X)$. A retained maximizer for $F$ has at
least the resulting score, and removing only $N_X(Y)\subseteq F$
cannot reduce its score further. This proves~\eqref{ind}.
At no step was a child queried with an artificial rounded set.
\end{proof}

Each vertex contributes its weight to at most $H_0$ internal
node weights. At the root the additive error is at most
$2\delta H_0 W$. For error $\xi W$ choose
$\delta=\xi/(2\max(1,H_0))$. The pool size and number of trials
per node are bounded by a constant power of the list bound.
This proves an additive algorithm in time
\[
 (2k'(1+\log n)/\xi)^{O(k')} |I|^{O(1)}
       \ \le\ 2^{O(k'\log(2k'/\xi))}|I|^{O(1)}.
\]
For the last inequality, with $x=1+\log n$, use
$k'\log x\le k'\log(2k')+O(x)$ from $\log t=O(t)$ for $t\ge1$.
Thus the polynomial degree is absolute.

\subsection{Balancing a layout and handling both independent sides}

For completeness, rebalance the original rooted tree by working with
a subtree minus at most one descendant subtree. With $m\ge2$ remaining
leaves in a task without an exclusion, follow a child with more than
$m/2$ leaves as far as possible. Separate its two children and the
part outside the last node within the task. All three have size at
most $m/2$. In a task with one excluded subtree rooted at $v$,
take the last node on the path to $v$ with more than $m/2$
remaining leaves below it. Use the same split, keeping the exclusion
in the child towards $v$ and omitting empty parts. Only the full
child off the path can exceed $m/2$, and the next step there halves
its size. Suppress one-child nodes and use one extra binary node
to implement a ternary split. The height is $O(1+\log n)$.

Each new leaf set is a subtree minus at most one subtree or the
union of two such sets. It is separated from its complement by
at most four original tree edges, in the sense that any path
between opposite leaves traverses at least one of these edges.
Assign each edge of a matching across the new cut to one original
edge on this path and to a direction. The assigned pairs at each
fixed original edge and direction still have independent outside
ends and no extra opposite-side edges among themselves.
Consequently $k'\le8\max(1,k)$ in the first setting. This
balancing takes polynomial time.

For the sim-width bound, first apply Lemma~\ref{clique} with
$q=8p$. Drop the vertices of weight zero. This uses at most
$W/(8p)$ of the packing error allowance and leaves $\omega<8p$.
If there are no vertices left, the empty packing suffices.

The surviving rectangle graph can be colored with at most
$\omega(8(\omega-1)+1)$ colors. For the edges where a corner
of a rectangle belongs to the other, orient from an owner of
such a corner. Outdegree is at most $4(\omega-1)$. The same
holds in every induced subgraph, giving a greedy coloring with
$8(\omega-1)+1$ colors by repeatedly removing a vertex of small
degree. All remaining intersections have opposite strict
containments of the horizontal and vertical projections. They
are comparabilities of the strict order given by these two
containments. Indeed if neither projection direction gives
such opposite containments, a corner belongs to the other
rectangle. The ranking of endpoints avoids equalities.
Color the second graph by longest chain ending at each vertex.
A chain is a clique, so at most $\omega$ colors are needed.
Take the product coloring.

In a matching counted in the first definition select a largest
color class of the inside ends. Its matched pairs now form an
induced matching of the original graph. Restricting a layout to
an induced subgraph cannot increase the two cut bounds, since
each surviving cut comes from an original edge. Thus we can
use $k=O(p^2\max(1,s))$ before balancing.

\paragraph{When the layout covers only a residual.}
For a full layout, compute any optimal half-integral solution and
restrict the layout to its half-valued vertices. The restricted input
in Theorem~\ref{cover} needs a little more care. Even on one unit-weight
edge both $(1,0)$ and $(1/2,1/2)$ are optimal, with different residuals.

In the restricted case, let $H$ be the union of the layout leaves and
the supplied deletion set. If the corresponding optimal partition
$(Z,H,F)$ is given, use it. Otherwise we recover a compatible partition.
Fix every vertex of $U=N_{V\setminus H}(H)$ to one, and put
$B'=V\setminus(H\cup U)$. The promise gives an integral solution on
$B'$ attaining its fractional optimum. Indeed the promised solution is
integral there, and any fractional improvement would extend with halves
on $H$ and ones on $U$, contradicting optimality.

To recover an integral optimum on $B'$, take one vertex at a time.
Try fixing its value to zero or one, forcing its neighbors to one
in the zero case. Remove the fixed vertices, account for their cost
and use the minimum cut of Section~\ref{algorithm} on the rest.
At least one choice preserves the fractional optimum since an
integral optimum exists. Any preserving choice extends to a
half-integral optimum. The exchange in Lemma~\ref{half} gives an
integral optimum agreeing with all its zero and one values.
Thus the remaining instance again has equal integral and fractional
optima. At most $2n$ tests recover the required partition.
This argument uses only the promised vertex set $H$.

\begin{proof}[Proof of Theorems~\ref{cover} and~\ref{simintro}]
Apply Lemma~\ref{half} with the optimal partition obtained above
and write $W_{\rm res}=w(H)$.
A residual with at most one vertex can be solved directly.
On this residual, allow the stated initial deletion and, when
needed, the clique weight reductions. Use the additive algorithm
with $\xi=1/(4p)$. In original weights the returned packing loses
at most
\[
                W_{\rm res}/(8p)+W_{\rm res}/(8p)
                             +W_{\rm res}/(4p)=W_{\rm res}/(2p).
\]
Take its complement on the residual and add $F$.
The cost increase is at most $1/p$ times the optimum cover cost.
For $k$ use $k'\le8\max(1,k)$. For $s$ use
$k'=O(p^2(s+1))$ after the weight reduction and balancing.
Substitution in the time bound for the merge gives both claims.
\end{proof}

\section{Why a width bound alone cannot settle weighted cover}\label{obstruct}

A natural plan after Theorem~\ref{cover} is to delete a small fraction
of the weight and look for a layout of small sim-width. We show
that this plan cannot work on all rectangle graphs. We then give
an approximation on the very same examples using the weights of
the neighborhoods.

\begin{theorem}[A robust obstruction]\label{neg}
For some absolute $c>0$ there are arbitrarily large connected
unit-weight rectangle graphs on $n$ vertices with the following
properties.
\begin{enumerate}
\item The unique optimum of the fractional vertex cover relaxation
is one half at every vertex.
\item After deleting any at most $cn$ vertices, every layout of
the remaining graph has sim-width $\Omega(\sqrt n)$.
\end{enumerate}
In particular the deletion allowed in Theorem~\ref{cover} cannot
always produce width bounded by a function of $p$, even if every
possible layout is tried. For this implication fix any integer
$p\ge 1/(8c)$ and let $n$ grow.
\end{theorem}

\begin{proof}
Take $m$ horizontal bars $H_i$ in increasing height and $m$ vertical
bars $V_j$ in increasing horizontal order. A permutation $\pi$ of
$1,\ldots,m$ specifies their spans. Use
\[
 \begin{split}
 H_i&=[-10,10\pi(i)+1]\times[10i-1,10i+1],\\
 V_j&=[10j-1,10j+1]\times[-10,10\pi^{-1}(j)+1].
 \end{split}
\]
The bar $H_i$ meets $V_{\pi(i)}$. For $i<i'$ the two matched
pairs have an extra cross edge precisely when $\pi(i)>\pi(i')$.
Indeed $H_i$ meets $V_j$ exactly when $j\le\pi(i)$ and
$i\le\pi^{-1}(j)$. Increasing subsequences of the permutation
therefore give induced matchings.

Join consecutive horizontal bars with two short vertical connectors
per gap in the strip $-7\le x\le-5$. Their vertical spans are
$[10i+1/2,10i+11/2]$ and $[10i+9/2,10(i+1)-1/2]$.
They meet each other and each meets just one of the two bars.
Use transposed connectors along the vertical bars. The graph on either set of bars together with its
connectors is a subdivided path. The two sets of connectors do
not meet. Figure~\ref{bars} shows the two kinds of connections.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.68cm,y=.58cm,thick,font=\small]
\foreach \i/\j in {1/4,2/2,3/6,4/1,5/3,6/5}{
  \draw[blue,line width=2pt] (-.80,\i)--(\j+.06,\i);
  \draw[jade,line width=2pt] (\j,-.80)--(\j,\i+.06);
}
\foreach \i in {1,...,5}{
  \draw[rust,line width=1.6pt] (-.50,\i+.03)--(-.50,\i+.97);
  \draw[rust,line width=1.6pt] (\i+.03,-.50)--(\i+.97,-.50);
  \fill[rust] (-.50,\i+.50) circle (1.9pt);
  \fill[rust] (\i+.50,-.50) circle (1.9pt);
}
\foreach \i/\j in {1/4,2/2,3/6,4/1,5/3,6/5}{
  \fill[blue] (\j,\i) circle (2.5pt);
}
\node[anchor=west,align=left,text=blue] at (7.2,5.25)
 {Blue dots mark pairs\\$H_i,V_{\pi(i)}$.};
\node[anchor=west,align=left,text=rust] at (7.2,3.0)
 {Short connectors form\\two subdivided paths.};
\node[anchor=west,align=left] at (7.2,.7)
 {An inversion gives an\\extra intersection.};
\end{tikzpicture}
\caption{Bars and connectors for the permutation $(4,2,6,1,3,5)$.
The private cycles are omitted.}\label{bars}
\end{figure}

We need two properties of $\pi$. Temporarily suppress the connectors
and ignore the extra intersections. In this auxiliary graph of
two paths and a matching, every partition with at least $m/2$ bars
on each side must cut at least $\beta m$ edges, where
$\beta=1/1000$. Also the longest decreasing subsequence must have
length at most $\ceil{4\sqrt m}$. Both properties hold with probability
tending to one for a uniform permutation.

For the first property, if the path edges have fewer than $\beta m$
transitions, there are at most $4S^2$ possible partitions, where
$S=\sum_{j\le\beta m}\binom mj$. Specify the first side on each
path and the transition positions. For a fixed partition let $a,b$
be the counts of horizontal and vertical bars on one side. Fewer
than $\beta m$ crossing matching edges require $|a-b|\le\beta m$.
The balance condition gives $m/5\le a\le4m/5$. The images of the
$a$ indices are a uniform $a$-subset of the vertical indices and
must have symmetric difference at most $\beta m$ with the fixed
$b$-subset. The union bound over the fixed partitions is therefore at most
\[
                4S^3/\binom m{\floor{m/5}}=o(1).
\]
For example $S\le(e/\beta)^{\beta m}$ by the binomial theorem and
$\binom m{\floor{m/5}}\ge5^{\floor{m/5}}$. For a decreasing
subsequence of length $l=\ceil{4\sqrt m}$, the expected number is
$\binom ml/l!\le(e^2m/l^2)^l=o(1)$.

Finally, attach two private five-cycles to each of the $6m-4$
bars and connectors by one edge from each cycle.
Each original rectangle has an exposed open boundary interval,
so use two disjoint small boxes there. In local coordinates with
the old rectangle below height zero, use the following five rectangles, rescaled to fit
inside the box. Only the first meets the old rectangle.
\[
 [0,5]\times[-1,1],\quad [4,5]\times[1/2,5],\quad
 [2,9/2]\times[4,5],\quad [0,5/2]\times[4,5],\quad
 [0,1]\times[1/2,5].
\]
Assign dual weight $1/2$ to each attachment edge, and weights
$1/4,3/4,1/4,3/4,1/4$ in cyclic order starting and ending at
the attachment vertex. All other edges have dual weight zero.
Every incident sum is one. Multiplying the edge inequalities by
these weights and summing yields $\sum_v x_v\ge n/2$. Taking
every $x_v=1/2$ attains this bound. Equality forces
every cycle and attachment edge tight. The odd cycles force halves
and hence so do all attachments. This proves uniqueness.

There are $n=11(6m-4)$ vertices. Take $c=\beta/1000$, delete
at most $cn$ vertices and consider any layout. Give the surviving
bar leaves unit mass and every other leaf zero mass. A centroid
has at most half the mass in each incident branch. Some such
branch has at least a third since the degree is at most three.
Its edge thus separates the surviving bars with at least $m/2$
on either side for large $m$. Extend this partition arbitrarily
to the deleted bars. At least $\beta m$ auxiliary edges cross.
A deleted bar destroys at most three auxiliary edges and a
deleted connector destroys at most one. At least $\beta m/2$
crossings survive.

If at least $\beta m/4$ are path edges, one of the two paths
has at least $\beta m/8$ such edges. Each has a crossing edge
in its three-edge realization. Keeping every third eligible gap
along that path gives an induced matching of size $\Omega(m)$.
Otherwise at least $\beta m/4$ matched bar pairs cross the cut.
Partition these pairs, in horizontal index order, by the length
of a longest decreasing subsequence ending there. Each class
is increasing and there are at most $\ceil{4\sqrt m}$ classes.
The largest gives an induced matching of size $\Omega(\sqrt m)$
across the cut. This proves the claimed lower bound.
\end{proof}

\subsection{Approximate neighborhoods can be much smaller}

Here is a positive statement about exactly the same obstruction.
The permutation can be chosen to satisfy the two preceding
properties and the following two, simultaneously. Reflect the
second coordinate and use points $(i,m+1-\pi(i))$ with the
coordinatewise order.
\begin{enumerate}
\item The number of antichains of these points is at most
$\exp(3\sqrt m)$. Indeed its expectation is
$\sum_{l=0}^m\binom ml/l!\le\sum_l m^l/(l!)^2\le\exp(2\sqrt m)$
because an antichain is a decreasing subsequence in the
reflected coordinates. Use Markov's inequality.
\item For every $2\le g\le\sqrt m$, split each coordinate into
$g$ consecutive blocks as equal as possible. Every monotone
path of boxes from the upper left to the lower right, moving
one box right or down at each step, contains at most $128m/g$
points. To see this, fix a path. Its boxes cover at most
$2g\ceil{m/g}^2\le8m^2/g$ individual positions. For
$l=\ceil{128m/g}\le m$ the probability of at least $l$ points
there is at most
\[
  \binom{\floor{8m^2/g}}{l}\frac{1}{m(m-1)\cdots(m-l+1)}
      \le\left(\frac{8e^2 m}{gl}\right)^l
      \le(e^2/16)^l.
\]
Only choices of positions in distinct rows and columns are
possible, each with the displayed reciprocal probability.
The product in the denominator is at least $(m/e)^l$ by
taking the $l$ largest factors of $m!$ and using
$m!\ge(m/e)^m$. For $l>m$ the event is impossible. The union
bound over at most $4^g$ paths at each $g$ tends to zero
since $m/g\ge\sqrt m\ge g$.
\end{enumerate}
Both conditions hold with probability tending to one.
\begin{proposition}\label{stairs}
For the resulting family, with its displayed representation,
weighted cover with the unit weights of Theorem~\ref{neg} can
be approximated within $1+1/p$ in $2^{O(p)}|I|^{O(1)}$ time.
\end{proposition}
\begin{proof}
Take $g=128p$. Associate $H_i$ with $(i,m+1-\pi(i))$ and
$V_j$ with $(\pi^{-1}(j),m+1-j)$. A vertical bar with point $v$ meets exactly the
horizontal bars with points at most $v$. For any packing, the
horizontal bars forbidden by its vertical bars are the trace of
a downward closed region.

If $g>\sqrt m$, enumerate all antichains and use their downward
closures on the points. Every ideal is obtained from its maximal
elements. The enumeration takes polynomial time per antichain
by extending an increasing list of indices only by incomparable
points. By the first property this takes $2^{O(p)}|I|^{O(1)}$
time. These choices give the exact forbidden sets.

Otherwise round the region outwards to the union of blocks it
meets, on the array of integer positions. Any block with both
included and excluded positions is on a single monotone path
of blocks. Indeed if two such blocks were strictly ordered in
both block indices, a point of the region in the larger would
force the whole smaller block into the region. Thus the mixed
blocks are ordered by increasing first and decreasing second
block index, allowing ties. Connect them by unit steps.
By the second property the extra points number at most
$128m/g$. Try all $\binom{2g}{g}$ downward closed sets of blocks.

For either enumeration forbid all horizontal bars in the
chosen set. Forbid all vertical bars having a neighbor among the remaining horizontal
bars. This leaves two disjoint subdivided paths with their private
cycles, possibly with vertices removed. Optimize exactly on these
graphs. For instance, for each original path vertex and each of
its two possible membership values optimize the two attached
cycles independently, then use the two-state recurrence along
the path. The rounded choice for an optimum packing preserves
its vertical bars and loses at most $128m/g$ horizontal bars.
The cover optimum is at least $n/2$, so the resulting loss is
within the allowance.
\end{proof}

Thus a uniform bound on the number of
edges in an induced matching across a cut is too strong for a
deletion theorem. The actual list property~\eqref{approxN} is
weaker. For an arbitrary binary merge tree, the proof of Lemma~\ref{merge}
also permits a separate error $\eta_X$ at each node in place
of $\delta w(X)$, with total error at most $2\sum_X\eta_X$.
Thus another sufficient condition is to construct lists of
size $2^{\mathrm{poly}(p)}|I|^{O(1)}$ with total error at most
$W_{\rm res}/(4p)$ in that same time. This remains open for all
rectangle graphs. The obstruction is a statement about layouts
and deletion, with no running-time lower bound for weighted cover.
\section{Conclusion and open questions}\label{end}
For unrestricted weighted vertex cover the degree of the input
polynomial can be made independent of the requested accuracy.
Two facts make this possible. On the half-integral residual the
total weight is at most twice the minimum cover cost. In the
packing algorithm, a local description of each connected group
uses just one freely chosen input corner. The separate maximizations
in the combination step prevent the number of such groups from
entering the degree.

\paragraph{Interpretation of the running times.}
The unrestricted bound is primarily of theoretical interest. Its
polynomial degree is absolute, but the parameter factor is doubly
exponential. The separator algorithm also uses large constants,
including $K=2^{18}$. The value $m=1000p$ in the appendix is used
only in the existence proof. The algorithm never constructs those
$m$ versions of the geometric orders.

\paragraph{Open questions.}
The main open question is whether the unrestricted dependence can
be reduced to $2^{p^{O(1)}}$. Theorem~\ref{transfer} would suffice
if a comparison tree with $p^{O(1)}$ supports and children could
retain all but $W/(4p)$ of an optimum packing. This condition
uses total weight and need only hold after the cover reduction.
A different possibility is to keep the exponential bound on the
number of supports and exploit dependencies between them so that
the algorithm is single exponential in a polynomial in $\log B$
and $p$.

Theorem~\ref{neg} limits a third approach. Small sim-width after
deleting a little weight would suffice, but some half-integral
instances admit no such layout. It remains to construct trees and
short lists of approximate neighborhoods directly, possibly
assigning more error to some nodes than to others. A useful first
step would be to combine the separators of Section~\ref{sparse}
with such lists on cuts containing many crossing pairs.

\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research
Foundation) -- Project number 453769249, Fine-grained complexity
and algorithms for scheduling and packing.

\paragraph{Use of artificial intelligence.}
Klaus Jansen proposed the questions and directed the investigation.
OpenAI's ChatGPT was used extensively to develop arguments, check
examples, search the literature and draft the manuscript, including
the proofs.

\clearpage
\phantomsection\pdfbookmark[1]{References}{biblio}

\clearpage
\appendix
\section{Proof of the segment dissection theorem}\label{app}

For completeness we prove Theorem~\ref{segmentbound}. This appendix
uses the successive thresholds and coordinated orders of
Kisfaludi-Bak~\cite{K} and the improved dependence of Basu
Roy~\cite{BR}. The result serves as the geometric input in~\cite[Lemma~1.5]{J}. We include the details of
repeated visits to an interval and the passage from orders to a
dissection. The proof is existential. The cover algorithm never
builds the auxiliary partitions in this appendix. Here $\Lambda$ denotes the ratio of successive thresholds,
$m$ the number of versions and $t_*$ the index of the last scale.
All three are local to the appendix.

\paragraph{Why several orders?}
A vertical cut crossing many horizontal segments sees their heights
in increasing order. One would like to cut between two heights
on both sides at once. Elsewhere the relevant order can be on
vertical segments. Each agreement on one side may require more
agreements on the other. We construct $m$ versions of the orders.
If a long sequence of agreements survives, it can survive in only
a few versions. Losing a segment in a few versions is affordable
because the final dissection will use one version only.

Here is the plan. Section~\ref{panels} partitions the frame into
simple regions with levels along which segments can be processed.
Section~\ref{orders} joins intervals of levels and controls the
lengths of the resulting paths. Section~\ref{tools} proves two
elementary tools. Section~\ref{sweep} uses the orders to draw
cuts and bounds their cost.

Fix $m\ge2$ and an integer ratio $\Lambda\ge2$ to be chosen last.
We shall take $m=1000p$. Assume $N\ge1$, as the empty case is
immediate. We may assume all endpoint coordinates of distinct
segments are different on each axis. Indeed the supporting lines
of parallel segments are distinct. By extending the ends slightly
along the same lines we can avoid all remaining coincidences.
The positive minimum distance between segments and from them to
the frame permits these extensions. Isolating an extended segment
isolates the original one.

\subsection{Geometry at successive thresholds}\label{panels}
Start with the least power of \(\Lambda\) strictly greater than \(N\), then divide by \(\Lambda\) until reaching \(\Lambda\). Initially all segments are free. Work strictly inside the frame. At threshold \(d\), as long as possible draw an axis-parallel segment, called a \emph{spine}, crossing at least \(d\) free segments transversely and avoiding all earlier spines and their assigned segments. Choose all three new coordinates generically, avoiding input endpoint coordinates and earlier spine coordinates on the respective axes. Assign every segment it crosses to it and remove these segments from the free list. The part of an assigned segment on one side of the spine is an \emph{arm}. A segment and its spine meet at the common base of its two arms. A spine and its assigned segments form a tree, called a comb. We keep the combs even if we later give up some of their segments.

Omit the initial thresholds with no spine, keeping the last such threshold as \(d_0\). Number the remaining thresholds \(d_i=d_0/\Lambda^i\), \(1\le i\le t_*\), so \(d_{t_*}=\Lambda\). If no spine is used, take \(t_*=0,d_0=\Lambda\). At the end of scale \(i\) let \(\beta_i\) denote the number of spines so far. We will use two estimates.
\begin{enumerate}
\item An axis-parallel line segment meeting the current combs in at most a constant number of connected portions meets \(O(d_i)\) free segments. Indeed the free segments are disjoint from the combs. In each remaining open gap shorten the test segment a little and perturb it. All interior transverse crossings persist. Endpoint contacts and a possible collinear overlap contribute only a constant by the coordinate convention. If \(d_i\) transverse crossings persisted a new spine would have been possible. At scale zero the assertion follows from the stopping rule or from \(d_0>N\).
\item A spine introduced at threshold \(d\) contributes at most \(d(1+1/\Lambda+\cdots)\le2d\) to the sum below. It acquired at least \(d\) segments and no segment is assigned twice. Consequently
\begin{equation}\label{spinesum}
             \sum_{i=1}^{t_*} d_i\beta_i\le 2N,
       \qquad d_0\le \Lambda N,\qquad d_1\le N\ \text{if }t_*>0 .
\end{equation}
\end{enumerate}

We need regions where a one-dimensional sweep respects many arms. A \emph{panel} has at most two designated straight sides on spines, its \emph{ports}. An arm is supported if its base is internal to a port and the arm except for its base is in the open panel. We give each point of the panel a real level. Levels are constant on supported arms and strictly monotone along the relevant port intervals. At any level there are two formal copies, one for each port, adding unused copies if necessary. A copy identifies a level and a side, even when a panel has only one relevant port. The copies are used for matching levels.

In a rectangle with opposite ports use distance along a port as the level. With only one port use its axis, and with no ports in a rectangle use either axis. For adjacent ports, after reflections and possibly an axis exchange, the panel has the form
\[
 [0,a]\times[0,b]\ \setminus\ \big([0,a_0]\times[0,b_0]\big)
\]
with the closure of the two-dimensional difference understood. The ports are the available parts of the left and bottom sides on the axes. Use \(\max\{f(x),g(y)\}\) as level, where \(f,g\) are continuous strictly increasing piecewise linear functions. Sublevel sets are growing boxes clipped to the panel, and the part of a level in the panel has only constantly many straight pieces.

To construct the functions, process supported horizontal arms in order of increasing height and vertical arms in order of increasing abscissa. Compare the next two. If the horizontal tip is strictly left of the vertical base coordinate, choose the horizontal arm. Otherwise the vertical tip is strictly below the horizontal base coordinate by disjointness. In this case choose the vertical arm. When one list ends choose from the other. Starting at \((a_0,b_0)\), for a horizontal arm record its height and choose a new abscissa strictly between the larger of the preceding abscissa and the tip, and the next vertical base or \(a\). For a vertical arm use the exchanged rule. The current point is always strictly below and to the left of the next unused base coordinates. The pairs therefore increase in both coordinates. Finish at \((a,b)\). Interpolate the two coordinates separately to the same increasing
sequence of levels. Extend both level functions strictly increasingly
below the initial coordinates where necessary. The level is constant along each chosen arm since its tip is strictly inside the corresponding side of the growing box. If a port has zero length use the rectangular rule.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.53cm,y=.53cm,font=\small]
\draw[gray] (0,0) rectangle (9,7);
\draw[teal!70!black,very thick] (4,.7)--(4,6.35);
\foreach \y/\l/\r in {1.4/1/6.6,2.4/2.1/8,3.8/.8/6.8,5.6/1.6/7.9}{
\draw[thick,blue!75!black] (\l,\y)--(\r,\y);
\fill (4,\y) circle(2pt);}
\node[above] at (4,6.35) {spine};
\node at (2.5,4.4) {arm};
\begin{scope}[xshift=6.9cm]
\fill[teal!7] (0,2)--(0,7)--(8,7)--(8,0)--(2,0)--(2,2)--cycle;
\fill[teal!19] (0,2)--(0,5)--(6,5)--(6,0)--(2,0)--(2,2)--cycle;
\draw[gray] (0,2)--(0,7)--(8,7)--(8,0)--(2,0)--(2,2)--cycle;
\draw[teal!70!black,very thick] (0,2)--(0,7) (2,0)--(8,0);
\draw[blue!75!black,thick] (0,3)--(2.6,3) (4,0)--(4,3.6) (0,6)--(6.6,6) (7,0)--(7,4.8);
\draw[red!65!black,dashed,very thick] (0,5)--(6,5)--(6,0);
\node[above] at (6,5) {\((x,y)\)};
\node at (.9,1.3) {\((a_0,b_0)\)};
\end{scope}
\end{tikzpicture}
\caption{A spine with four assigned segments, and a panel with two ports. The dashed level bounds an initial part containing the first horizontal arm and the first vertical arm.}\label{panelpicture}
\end{figure}

\begin{lemma}[Panels and changes of level]\label{armlemma}
At scale \(i>0\), suppose there were \(s\) panels and unsupported arms in total at the preceding scale. We can partition the frame into \(O(s+\beta_i)\) panels with \(O(s+\beta_i)\) unsupported arms. Every side and every level of a panel meets \(O(d_i)\) free segments. The bases of all arms supported at both scales transfer on their own side of a spine by \(O(s+\beta_i)\) strictly monotone piecewise linear interval bijections between copies.
The maps are independent of the versions used later, and no image
copy belongs to a port on a new spine. Both the domains and the images on a given copy are disjoint. If both copies of a new level are images, their preimages are copies of one old level of one old panel.
\end{lemma}
\begin{proof}
We first construct panels for the current combs alone. We then
refine them using the previous panels. The second step is needed
because a new level may identify two different old levels if its
order is chosen independently.

\paragraph{The rectangular subdivision.}
Extend each arm outward from its tip and each spine outward from
both ends, in any order. Stop each extension at the first other
comb, earlier extension or frame. No ray can hit an extension
of its own comb. The arms are parallel and the spine passes
through their bases. Genericity prevents a hit on any future tip
or on an existing junction. Thus each extension makes a T.

The graph including the frame is connected. Otherwise, among
the rightmost vertices of a detached component, take the highest.
It can have neither a neighbor above nor one to its right, which
is impossible at a crossing or a T. The sectors inside the frame
have angles $90^\circ$ or $180^\circ$. Thus the boundary walk of
each bounded face has only convex turns. There are four such
turns by the turning formula. One can apply the formula just
inside the face, rounding each incident sector separately.
Consequently every bounded face is a rectangle.

Write $\beta=\beta_i$ and let $e$ be the number of extensions.
Label the edges by comb, using a separate label for the frame.
The label continues straight through a T. Its two right-angle
sectors each give a change of label. At a base the label does
not change. Every face has at least two changes. Indeed one
change is impossible on a closed walk, each extended comb is
a tree, and the frame alone cannot bound a face when $\beta>0$.
Exactly $\beta$ extensions connect previously separate components.
The others each add one bounded face. Thus there are $1+e-\beta$
bounded faces, and the sum of the numbers of changes in excess
of two is
\[
             2e-2(1+e-\beta)=2\beta-2 .
\]

\paragraph{Keeping ports on the actual spines.}
Set aside as separate rectangles without ports the following faces.
\begin{itemize}
\item Keep every face with more than two changes or a frame corner.
\item At the terminal T of a spine extension keep the faces in both
right-angle sectors.
\item Keep every face whose closure contains an original spine endpoint.
\end{itemize}
The last two rules concern different points. The end of an actual
spine may lie strictly inside a straight side long before the
extension reaches its T. The last rule makes sure that a remaining
side cannot straddle the end of the actual spine. There are at most
two incident faces at each such endpoint by genericity. The three
rules together set aside at most $(2\beta-2)+4+4\beta+4\beta$
faces.

\paragraph{How the other faces join.}
At each change join the two right-angle sectors of the T if
both incident faces remain. Each remaining face has two changes
and two bases. Both changes involve an ending arm extension.
Along each connected sequence the pair of labels is constant.
We verify that the sequences are paths and determine their shapes.

\emph{Parallel spines or a frame side.}
Suppose the spines are vertical. A horizontal side cannot have
two bases since its arm line has a unique base. Thus each
horizontal side runs from a base to the end of an arm extension.
The vertical sides are on the two spine lines, or on one spine
line and the frame. The two sectors joined at a change have the
same horizontal extent and lie one above the other. The sequence
therefore follows height in a fixed strip and cannot close up.
Its union is a rectangle. Designate as ports only the sides
on actual spines. On a given side the whole chain stays on the
spine or stays on its extension, by the endpoint rule. The
horizontal-spine case follows by interchanging coordinates.

\emph{Perpendicular spines.}
Every change is between arms. Indeed an arm of one comb is
parallel to the other spine, and a change between the two spines
would involve the end of a spine extension. If the two bases were
opposite corners, they would belong to different labels and their
perpendicular spine sides would meet at a change, which was
excluded. They therefore share a side, necessarily on a spine.

Take the supporting lines of the spines as coordinate axes.
The side opposite the two bases is part of an arm line of the
other comb and stays on one side of its base. Reflect the axes
so the face lies in the positive quadrant. Its changes lie
strictly inside that quadrant, so neighbors at a change use the
same quadrant. Write $B(x,y)=[0,x]\times[0,y]$. Each face has
one of the forms
\[
 [0,x]\times[y',y]\quad (y'<y),\qquad
 [x',x]\times[0,y]\quad (x'<x).
\]
It is the closed difference of $B(x,y)$ and the smaller box
$B(x,y')$ or $B(x',y)$. The two changes are precisely the two
box corners that describe this step.

At a horizontal extension ending on a vertical arm at $(x,y)$,
the joined sectors are southwest and northwest of this point.
It is the larger box corner for the first sector and the smaller
one for the second. At a vertical extension the two sectors are
southwest and southeast, with the same conclusion. The steps
therefore concatenate in strictly increasing order of $x+y$.
There is no cycle. The union is the closed difference of the
last and first boxes. Each increase in height contributes a side
between bases on the vertical spine, and each increase in width
contributes one on the horizontal spine. These sides give the
ports. If only one coordinate increases we obtain a rectangle
with one port.

\paragraph{Support and free crossings.}
Each missing join at the end of a path is incident to a set-aside
sector. A set-aside rectangle has only four corners. This bounds
the number of paths, including isolated faces, by $O(\beta)$.

At an interior point of a port the inward normal runs to the far
side of the panel. An arm based there stops strictly before that
side. Indeed its tip is followed by a positive extension, and
the original arm cannot cross a straight boundary of the
subdivision away from its own base. Such a crossing would require
a four-way junction, whereas extensions stop at a T. This also
proves that the arm is in the open panel except at its base.
At a given base, look on the side of the spine into which the
arm points. If that base is not internal to a port there, it is
a corner of one of the resulting panels on that side. The
endpoint rule and the description of the strips ensure that
every actual spine side incident with a base on a joined panel
is a port. Set-aside rectangles have no bases internal to their
sides, since a base is a crossing. Thus there are $O(\beta)$
unsupported arms.

We need a local bound as well. A straight side of a panel follows
subdivision edges on a single line. Its own original comb portion
is connected, if present. At an interior transverse contact an
incoming extension stops short of being an original comb contact,
except for bases on the original comb itself. Thus the side meets
only constantly many connected portions of combs. Inside a joined
panel all subdivision edges are on the two labels, and no spine
is internal. In the box difference with inner corner $(a_0,b_0)$,
a horizontal arm at height below $b_0$ cannot pass through the
straight side at $x=a_0$. Above $b_0$ an interior horizontal arm
comes from the vertical port. The corresponding statements hold
for vertical arms. Only the lines $y=b_0$ and $x=a_0$ can give
additional interior portions. In a rectangular strip the same
argument uses its two straight sides. An exceptional rectangle
has empty interior intersection with the combs.

Use the levels constructed before the lemma. Each level contains
at most one supported arm per port since the port values are
strictly monotone. Together with the preceding local bound and
the constant number of straight pieces of a level, this bounds
its contacts with the combs by a constant number of portions.
The first crossing estimate of Section~\ref{panels} therefore
bounds the number of free segments hitting each side or level
by $O(d_i)$.

\paragraph{Refinement using the old ports.}
Call an arm continuing if supported both before and after the
new construction. On each side of an old spine overlay the old and
new port intervals. At either scale their relative interiors
are disjoint. Thus all overlays have total size $O(s+\beta)$.
On each new port separate consecutive continuing bases with
different old source panels. Also isolate any formerly unsupported
arm now supported from all other supported events in its panel.
There are at most $s$ such arms. Use level cuts in the intervening
gaps avoiding all supported bases. Supported events have distinct
preliminary levels by the interpolation above, or, for opposite
ports, by distinctness of the supporting lines of assigned
segments. A cut affects at most two ports. We get $O(s+\beta)$
bands, again rectangles or differences of nested boxes. Every
supported arm stays supported because the level is constant on it.

In a band, take on each port containing continuing bases their
closed span, possibly a singleton. This span lies strictly inside
both the old and the new port. If both ports have continuing bases,
both spines are old. All supported arms in that band then continue,
by the isolation rule and the fact that new assignments use new
spines. We distinguish three cases.

\emph{At most one continuing port.}
Keep the preliminary order. Only one copy of any level can receive
a transfer.

\emph{Two continuing ports from one old panel.}
For opposite ports use the same physical coordinate along both
spines. For adjacent ports the inward directions and the spine
lines determine the same two positive axes in both panels. Write
$f_{\rm old},g_{\rm old}$ for the old functions in these axes.
We make the new functions agree with the old ones on the full
spans of continuing bases, including all intermediate coordinates.

Here is an explicit interpolation for a band with inner corner
$(a_0,b_0)$ and outer corner $(a,b)$. On the $x$-axis keep the
old values at all vertical bases and at every horizontal tip
abscissa in $(a_0,a)$. Keep also every breakpoint of $f_{\rm old}$
inside the span of vertical bases. Use the exchanged prescription
on the $y$-axis. All values to be kept exist since the arms are
continuing. Choose one value below all kept values for both inner
coordinates and one above them for both outer coordinates.
Interpolate linearly on each axis, extending increasingly below
the inner coordinates when necessary.

The resulting functions are strictly increasing. For a horizontal
arm of height $y$ and tip abscissa $u>a_0$, the old strict
inequality $f_{\rm old}(u)<g_{\rm old}(y)$ is preserved at both
arguments. If $u\le a_0$, the new low value gives the strict
inequality directly. Vertical arms satisfy the symmetric argument.
This preserves the strict inequalities for the next scale as well.
Keeping the breakpoints gives equality of the old and new functions
on each whole transfer span. Singleton spans require only the
base value. All levels still have constantly many straight pieces,
independently of the number of interpolation points.

\emph{Two continuing ports from different old panels.}
For each port expand the span slightly at both ends within both
the old and the new port. The inward normals along the expanded
span run to a common far side in each panel. Use a rectangle
on this expanded span with depth strictly between the longest
continuing arm there and the smaller of the two available depths.
Such a depth exists because both panels support every arm in the
span. The two rectangles have disjoint interiors since their
interiors lie in different old panels. Keep each as a one-port
panel. Partition the remainder of the band into constantly many
rectangles without ports by the grid of the two rectangle
boundaries, without cutting their interiors. Every supported arm
in the band lies in its own rectangle except for its base on the
port. The remaining rectangles contain no supported arm in their
interiors. The local bound on additional comb portions still
applies. Thus the new sides and levels also meet $O(d_i)$
free segments.

\paragraph{The transfer maps.}
On the span of each continuing port let $\lambda_{\rm old}$ and
$\lambda_{\rm new}$ denote the two level functions of the physical
spine coordinate. Use the map
\[
             \lambda_{\rm new}\circ\lambda_{\rm old}^{-1}
\]
between the specified copies. It is a strictly monotone piecewise
linear bijection, with the singleton convention. There are at most
two maps per final panel. The spans on a fixed spine side are
disjoint closed intervals since each lies inside its own new
port. Strict monotonicity on each old port gives disjoint domains
on its copy. Each target port receives at most one map.

Finally, two incoming copies at one new level are possible only
in the common-source case. There the old levels agree on both
preimages, by the common physical coordinate or by equality
on the full spans. The two preimages are distinct copies of that
same old level. All maps depend only on the two panel systems
and are fixed before any version of Section~\ref{orders} is
considered. No image copy lies on a new spine. This proves all
assertions.
\end{proof}

\subsection{An interval construction for the orders}\label{orders}
At scale zero we have the frame, with height as its level.
We first describe the data for one scale. A level has two copies so
that a link on one port and a link on the other can be followed
consecutively. A version records which links may be used. It never
changes the partner of a copy.

On each new spine overlay the two lists of ports, one on each side. In each common interval match equal spine coordinates between the two copies, restricting to the span of bases with two supported arms. We call such an interval bijection a \emph{link}. An individual matched pair on this map is \emph{actual} if it represents a segment assigned at that base. Other pairs help transport the ordering. There are \(O(s+\beta_i)\) new links per scale by Lemma~\ref{armlemma}. At most one partner is specified at any copy of a level.
Auxiliary pairs as well as actual pairs keep this same prescribed
partner wherever retained. A version may omit an interval or a
pair but never substitutes another partner. The new links use no transferred copy since they lie on new spines.

For matching purposes a level is specified by its panel together
with its real value. A row is an interval of levels in a panel. A path consists of a list of rows with full bijections from each row to the next, changing to the other copy between links. A single row is allowed. Every row has a well-defined copy on each end of its traversal,
and a path never uses the same level twice. The rows have a common
interval parameter by composition of the bijections. The two unused copies on its first and last rows are its ends. A subdivision in the parameter divides all rows at once. We partition the level intervals among such paths and among closed paths, described below. Keep the pieces disjoint, using singleton rows at endpoints when
necessary. The maps used are strictly monotone and piecewise linear on intervals of any endpoint type. Extend to endpoints by one-sided limits when taking a subdivision. Ultimately only open intervals form two-dimensional pieces.

It is helpful to distinguish three sets of pairs. The geometric
matching specifies a unique possible partner for a copy. A version
stores restrictions of those maps. Of its stored pairs, only the
required pairs defined below have to survive whenever both arms
continue. An auxiliary pair may be dropped, but its partner cannot
be changed. For a closed path we specify separately which walks
on the stored pairs are allowed.

Each of \(m\) versions may use a different subset of the common
matching. In a version a processed actual pair is \emph{required}
if it has escaped rejection there and has continuously had both
arms supported since assignment. This requirement concerns matches
at a given scale. Rejections at later scales also count in the final
loss. A walk starts with a specified directed link at a specified level, changes copies and follows the next link, if any. Its length counts traversed links with repetitions. The matching common to the versions determines the continuation uniquely, if it exists. We need the following two bounds. The row bound applies to each path or closed path, whereas the count \(Q_i\) below is a sum over all versions.
\begin{lemma}[Simultaneous orders]\label{ordlem}
One can maintain \(m\) versions through all scales with the following properties.
\begin{enumerate}
\item Each path and the body of each closed path has at most \(2^m\) rows. Let \(Q_i\) count the panels, the unsupported arms and the total number of rows over the versions. Then
\[
           Q_0=O(m),\qquad Q_i\le 2^{O(m)}(Q_{i-1}+\beta_i).
\]
\item Averaged over the versions at most \(5N/m\) segments are rejected in forming the orders over all scales. In each version, an unrejected segment supported on both sides
continuously from its assignment keeps its match. End levels of rows will be charged separately.
\item Within a path or closed path there is a real-valued rank, with ties permitted, giving both levels of every required match the same value. Each prefix has at most \(O(m)\) intervals per row. At a rank the division of the prefix inside a row and all possible limiting positions at that rank can be described by \(O(m)\) levels.
\end{enumerate}
\end{lemma}

The proof separates three questions. How long may a path be if
several versions still agree on it? How often may a walk return
to the same row? Which of these agreements survive a change of
scale? We first bound the length of a walk by the number of
versions that permit it. Section~\ref{returns} describes the
additional rules for a return. Section~\ref{transferorders}
checks the bound after a join and after a change of scale.

\paragraph{Why the return preserves order.}
A closed path consists of an ordinary path, called its body, and
a partial link from its last end back to its first. Call this link
the \emph{return}. In Figure~\ref{fig:closure} it takes the last
copy at $x$ to the first copy at $\rho(x)$. The function $\rho$
is increasing in the common parameter.

To see this, give a port sign $+1$ if its increasing level direction
follows the counterclockwise boundary orientation and $-1$ otherwise. The two port signs in a panel with two used ports are opposite. Matching equal physical coordinates between two sides has sign minus the product of their signs. In a circuit every row contributes its two opposite signs and each link one minus sign. The product is positive. Transferred links still match equal physical coordinates. The sign calculation applies also to a one-row return.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \p/\u in {0/1,4.35/2,8.7/3}{
 \draw[fill=blue!5,draw=blue,thick] (\p,.05) rectangle +(2.3,1.08);
 \node at (\p+1.15,.85) {row $\u$};
 \fill[jade] (\p+.32,.37) circle(2.4pt);
 \fill[jade] (\p+1.98,.37) circle(2.4pt);
 \draw[blue,->,thick] (\p+.46,.37)--(\p+1.84,.37);
}
\foreach \p in {0,4.35}{
 \draw[->,jade,very thick] (\p+1.98,.37)--(\p+4.67,.37);
 \node[jade] at (\p+3.33,.68) {link};
}
\draw[rust,->,thick,rounded corners=5pt] (10.68,.37)--(10.68,-.65)--(.32,-.65)--(.32,.33);
\node[rust,fill=white,inner sep=3pt] at (5.5,-.65) {return to the first row at $\rho(x)$};
\node[blue] at (5.5,1.54) {All three rows are traversed at parameter $x$.};
\end{tikzpicture}
\caption{A closed path with three rows. The dots are the two copies
of a level. Short arrows inside a row change copies. Each link between
rows is a bijection on the full parameter interval. The return is
defined only on a subinterval and can change the parameter.}
\label{fig:closure}
\end{figure}

\paragraph{The induction assertion.}
We specify below which walks of a version are allowed, distinguishing the walks used to bound length from the order used to cut. All subpaths of a path are allowed. For every physical walk \(W\) allowed in \(r\ge1\) versions, maintain
\begin{equation}\label{powerwalk}
                              |W|+1\le2^{m-r}.
\end{equation}
Here a physical walk specifies all the levels and links it visits,
including the side of each traversal. A path is followed from a
chosen starting link without turning back, always changing copies
before the next link. The end of a path is a specified copy of
a row at one of its two extremities. The zero-length walk is
allowed at every level. The assertion holds before any addition.
A path through $u$ rows of a body has $u-1$ links and at least
one witnessing version. Thus~\eqref{powerwalk} gives $u\le2^{m-1}$,
which suffices for the stated row bound. We next show how to add
the new links of a scale after transferring the old data.

\paragraph{Pairing the ends for one round.}
The as yet untreated pairs on the new spines are pending. A pending end is unused in every version and is an end of an
ordinary path there. Initially the new spine uses no transferred
copy. Later in the scale, the two end intervals reserved for a
closed path lie entirely in the domains of pairs processed in
that round. Thus a pending copy never lies on a closed path.

\emph{Uniqueness of the opposite pending end.} For a pending copy \(x\), follow its current path using the other copy first, and ask whether the far end is pending. Across all versions giving a pending far end there is just one possible answer \(y\). Indeed the shorter of two such traversals follows the same links as the longer one. At its end the next copy is pending and cannot have been used in any version. The longer traversal must stop there too. This includes the case of a path with one row. Reversal shows that the relation \(x\mapsto y\) is a partial involution.

\emph{Subdividing the ends.} Here and below intervals may be
singletons. Partition the pending
ends into groups, called nodes for this round. A node has either a
single interval or two intervals paired by this involution. We give details of the size bound because an iterative overlay along new links could be very large. Let \(s'\) count present paths and closed paths in all versions plus the pending interval maps. First subdivide the pending ends at the path-end boundaries of all versions. In each version pull back the partition into pending intervals at the far end of every such path. The path ends on each copy are disjoint, giving \(O(ms')\) divisions altogether. Overlay these partitions and, on the matched domain of the involution, also use the images of their endpoints. Treat open endpoints by limits and isolate singletons where required. More precisely, include all endpoints and both one-sided
images at the initial boundaries. On each common open piece the
involution has a single continuous monotone formula and its inverse
is the same involution. Any new interior cut obtained by an image
therefore pulls back to an old endpoint. No iterative refinement
is needed. Hence the number of pieces is still \(O(ms')\). A matched piece cannot map to itself. In a version realizing
the pairing, this would put both ends of a path on the same copy
of the same row. Even a one-row path has two distinct end copies.

On each resulting pair of intervals the set of connecting versions, denoted by \(A\), is fixed, as are the paths from each end in all versions. The connecting paths agree link by link and induce identical maps on this restriction. In the other versions the far ends are outside the pending domain. In a single node the same last assertion holds for all versions if the node is unpaired. Subdivide the affected paths at these divisions. This costs \(O(m^2s')\) paths and pending pieces. Restrict pending maps by the boundaries in their two domains, a linear overlay for a monotone map. We do not propagate subdivisions of a pending map back and forth through adjoining nodes.

\paragraph{Choosing joins.}
For each node independently, with probability \(1/2\) choose all pending pairs internal to the node. Otherwise choose one of its end intervals uniformly to participate in external pairs. For an unpaired node the external choice has only one interval. An external pair is chosen exactly when both nodes chose the incident intervals. Its probability is at least \(1/16\). An internal pair has probability \(1/2\). Hence choices exist which process at least \(1/16\) of the pending actual pairs. Choose such an outcome. A path attached to a chosen external pair cannot continue through a second chosen pair, since only one of its pending ends could participate. Different subintervals of one end can be joined to different paths by restricting them separately.

\emph{The two omissions.} For every chosen pair omit it in a version
having maximum present path length at its first end, and do the
same at its other end. Resolve ties by the version index. These choices cost at most two rejections per actual pair, summed over versions. They are constant on the pieces just formed. In all remaining versions make the ordinary joins whenever the two
paths cannot return to each other. Each such join concatenates
disjoint paths, restricted first to the corresponding subintervals.
An unchosen part of the end retains its previous path. In particular this covers an internal pair in a version outside \(A\). All internal pairs of a paired node go between its opposite intervals, since each interval is on just one side of a new spine. There is at most one map between them. Each end interval lies
in one pending map domain, and the preimage of the opposite interval
under a monotone map is an interval. In the common parameter of the connecting versions it is the same increasing map \(\rho:I\to J\). Let \(A'\) be the connecting versions left after the two omissions. Both end intervals are viewed in the parameter of the connecting
path. Take the coordinate at its first end for this parameter in
every connecting version. The following construction is needed only if \(A'\ne\varnothing\).

\subsubsection{Returns to a previously visited interval}\label{returns}
Suppose first that \(I\) and \(J\) are disjoint. Split the rows at the two intervals and join the corresponding pieces of the two resulting paths. No walk can use two such joins. Otherwise we must also control repeated visits to the overlap.

\paragraph{A common subdivision by iterates.}
Extend \(\rho\) to an increasing piecewise linear homeomorphism of the real line. The extension is a convenience for making cuts and creates no matches. A singleton map can be extended by translation. Mark the endpoints of \(I,J\) and the two parameters of each actual pair on this map. In each open component where the extension moves points and which contains marks, take \(f=\rho\) or \(f=\rho^{-1}\) in the increasing direction of motion, so \(f(x)>x\). Starting at its least mark \(z\), use the consecutive elementary intervals with endpoints
\[
                     z,\ f(z),\ f^2(z),\ \ldots
\]
until their union contains the greatest mark. Use left-closed, right-open intervals and go strictly beyond the last mark. This terminates. A bounded increasing orbit converging to a point still in the open component would give a fixed point there by continuity. Consecutive elementary intervals are mapped bijectively one to the next by \(f\). The two ends of each moving actual pair belong to consecutive intervals, including when both are endpoints.

On each list choose a residue modulo \(m\) and put a division at the elementary boundaries having that residue. This forms consecutive blocks of at most \(m\) intervals. Under a uniform residue each moving actual pair is separated with probability \(1/m\). Fix residues giving at most this average total loss for the chosen pairs, and count the loss in every version. Complementary intervals outside the lists are called ordinary. Their actual returns are fixed points. Divide ordinary intervals at any endpoints of \(I,J\) in them, separating the individual endpoints. Thus we have finitely many ordered blocks, possibly a great many. On an ordinary block we will use the common coordinate as the order, while preserving the original map on auxiliary pairs.

\paragraph{The middle part and the two ends.}
Let \(U\) be the union of blocks wholly contained in \(I\cap J\). This is one interval, possibly empty. Each still required pair with one coordinate in \(U\) has both coordinates in the same block of \(U\). We can consequently drop all pairs with just one coordinate in \(U\). In each version of \(A'\) keep the path on \(U\) with the closing return restricted to pairs in \(U\times U\). Reserve both ends of this whole interval. Even where a partner was dropped, no future pending link is permitted to use a reserved copy. This is possible since every such end belonged to the map now being processed.

Use the following rule on \emph{every} moving block, including
the two possible partially covered blocks at the ends.
Within each moving block number its successive internal boundaries in the direction of motion. At those boundaries run through the indices in \(A'\) periodically, using the same physical order in every version. Across each boundary reject the actual pairs in the indicated
version. When opening a block, cut the whole transition there,
including its auxiliary pairs. While a block remains closed, the
stored map is unchanged and the omission governs repeated returns. This costs one additional rejection per moving actual pair at most. A sequence of \(t\) successive internal boundaries omits exactly \(\min\{t,|A'|\}\) distinct versions. The same count holds in reverse. For the length argument the following are the allowed walks in a closed path.
\begin{enumerate}
\item All walks using the body and at most one closing return from the stored map are allowed. The one return may go across a block division or a periodic omission.
\item A walk using at least two returns must stay in one moving block and use only returns across boundaries present in the given version. No repeated traversal is allowed in an ordinary block.
\end{enumerate}
\emph{Why one return is special.}
The first rule does not restore either initial maximum-length omission, since these versions never installed that closed path. Its role is to allow a later opening of the path without having to represent the boundaries of all its blocks. We always keep the distinction between the underlying matching, which is common, and the allowed walks, which depend on the version.

\emph{Bounding the number of pieces at the ends.}
Outside \(U\) only \(O(m)\) pieces of the return are needed. To check this, the left endpoints of \(I,J\) correspond under the extension, and so do the right endpoints. Two unequal corresponding endpoints are one iterate apart and were marked. The interval between them meets at most a constant number of elementary intervals. Equal endpoints cost at most a singleton. The remainder of the overlap outside \(U\) meets at most two partly included blocks, each with at most \(m\) elementary intervals. This proves the bound, including an empty middle. Outside the union of the two domains keep the unchanged path, splitting at the ends. On the other portions restrict the return map by the elementary
intervals at both ends and by the block and periodic omissions.
Keep a whole such restriction if it contains a required pair.
This keeps its auxiliary pairs too, avoiding a separate interval
for each actual pair. Fixed actual pairs are inside \(U\) by the choice for ordinary endpoints. The other restrictions move by one elementary interval each. Split at all endpoints of restrictions and propagate these cuts along the surviving chains. A cut has at most one successor and one predecessor at each step, and there are at most \(m\) steps in a block. This gives \(O(m^2)\) pieces per version. On each such piece the joined rows are a path with full interval maps.

\paragraph{An example.}
Figure~\ref{fig:omission} shows the return \(x\mapsto x+1\)
on four consecutive unit intervals. In a block with four elementary intervals and versions \(A'=\{2,4,5\}\), omit the first boundary in version 2, the second in 4, and the third in 5. A walk using the first two boundaries can be witnessed only in version 5 among these three. The geometric order can use the same three boundaries in every version. If later the body is cut at one link at every parameter, then a new path can travel through a single return, even across a block division. It cannot reach the next return because the body is broken. This is why the first rule allows one return.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {0,1,2,3}{
 \pgfmathtruncatemacro{\j}{\i+1}
 \draw[blue,fill=blue!5] (2.65*\i,0) rectangle +(2.65,.83);
 \node at (2.65*\i+1.325,.415) {$[\i,\j)$};
 \fill[jade] (2.65*\i+.83,.83) circle(2.4pt);
}
\foreach \i/\v in {0/2,1/4,2/5}{
 \draw[jade,thick,->] (2.65*\i+.83,.87) to[bend left=36] (2.65*\i+3.48,.9);
 \draw[rust,thick] (2.65*\i+2.65,.03)--(2.65*\i+2.65,-.25);
 \node[rust] at (2.65*\i+2.65,-.53) {omit in $\v$};
}
\node[jade] at (5.3,1.92) {Successive returns under $x\mapsto x+1$};
\draw[blue,thick] (0,-.82)--(0,-1.03)--(10.6,-1.03)--(10.6,-.82);
\node[blue,fill=white] at (5.3,-1.03) {one moving block};
\end{tikzpicture}
\caption{A four-interval block. The dots have the same fractional
part and receive the same rank for the sweep. The first two arrows
can be traversed together only in version 5 of the three versions
shown. The rule for a single return is separate.}
\label{fig:omission}
\end{figure}

\subsubsection{Length, transfer and total size}\label{transferorders}
\paragraph{Preservation of~\eqref{powerwalk} at a round.}
Fix a physical walk allowed in \(r\) versions after this round. Let \(t\) be the number of its links processed in the round, with repetitions. This count is the same in all its witnessing versions, as their physical copies are the same. If \(t=0\) the walk is inherited.

\emph{One new link.} If \(t=1\), let \(h'\) be the larger number of old links before and after the new one. The omitted version at the corresponding end had at least \(h'\) old links and followed the same physical path for its first \(h'\) links. This version cannot be a witness of the new walk. In fact,
starting from the pending copy and going backwards along the
longer old part determines that entire part uniquely. In the
omitted version the path from this copy reaches at least as far.
The pending copy is on an ordinary path, so this traversal is
allowed. This also applies if the longer part follows the new
link, by reversing the walk as needed. The old part thus had at least \(r+1\) witnesses. By induction,
\[
                 |W|+1\le 2(h'+1)\le 2\cdot 2^{m-r-1}=2^{m-r}.
\]
This covers a join of two single rows as well.

\emph{Repeated use of new links.} Suppose \(t\ge2\). Two
consecutive new links require an old path with both pending ends chosen. This forces internal mode at one paired node. All new links on the walk must then belong to that same node, in versions from \(A'\). Each complete intervening traversal has the old common length \(h'\) and each outer part has length at most \(h'\). The two or more returns must stay in one moving block.
Each return advances by one elementary interval in the direction
of traversal, so the walk crosses \(t\) successive boundaries. This applies also to the paths opened at the two ends of the overlap. Since it has a witness, \(t<|A'|\). At least \(t\) versions from \(A'\) are missing among its witnesses, so the complete intervening path was available before the round in at least \(r+t\) versions. Hence
\[
         |W|+1\le (t+1)(h'+1)\le(t+1)2^{m-r-t}\le 2^{m-r},
\]
using \(t+1\le2^t\). This proves the induction step. In particular the row bound does not have to be multiplied by the number of visits to a return interval.

\paragraph{Changing scale.}
We verify how to start a new scale with the old orders. The interval bijections in Lemma~\ref{armlemma} are the same for every version. First transport the geometric matching provisionally wherever
both its copies have images. For each version retain only the
restrictions specified below. We must preserve every required
pair whose arms continue, and every walk allowed after transfer
must lift to an allowed walk before transfer. Preserving every
auxiliary pair as a link of an open path could violate the second
condition. At a row, two old copies can go to different new levels, breaking
the passage through that row. Conversely two incoming copies at one new level came from one old level. In particular the operation cannot splice unrelated parts of old paths.

\emph{Locating the breaks.} To implement the transfer, first split at the endpoints of the transfer intervals. Also pull back the subdivisions induced by the two image partitions on each new panel. If only one image is present the other copy is free. If two are present, the consistency in Lemma~\ref{armlemma} identifies their preimages pointwise. In particular, two transported copies of one old row keep their
common level exactly where their images are paired on the new
panel. A second incoming copy there cannot belong to another
old row, by consistency and uniqueness. Thus the decision which
old passages remain is constant on each of the resulting intervals,
with endpoints treated separately.

On a path pull these divisions back to its parameter through the full row maps and cut all rows at them. Keep maximal connected lists of transported rows, splitting a row with two separated copies into its two images. Unused portions of new panels receive single rows. At a closed path the same instruction requires extra care.
\begin{enumerate}
\item \emph{A division inside a moving block.}
Open that entire block before the transfer, using all its elementary
intervals. At a common endpoint include both incident moving blocks.
For each opened block discard all closing pairs with exactly one
end in the block. Inside the block discard every transition across
a boundary omitted in this version. A required return stays inside one block and avoids the periodic omission in the version under consideration. Thus cutting the chain at such omissions loses no required pair. Restrict to full interval bijections by transporting all additional divisions along the chain, starting with the whole elementary intervals and clipping only afterwards. Indeed, the surviving transitions between elementary intervals
form subchains of a line. Each internal transition of a whole
moving block is a full bijection before clipping. At creation
the block lies in $I\cap J$, and later restrictions to consecutive
whole blocks have preserved all its internal transitions on the
stored map. Hence subdivisions can be pulled back along the chain
before any portions are discarded. No two ends of a partially
covered interval are identified in this operation.
\item \emph{An ordinary interval.}
Treat only ordinary blocks touched by a division in this step.
Cut at the necessary transfer divisions, isolating a
singleton at a division if needed. On each resulting piece $V$
retain the return only on $V\cap\rho^{-1}(V)$. A required return
here is fixed, so none is lost. Apply the uniform cases below to
each piece, treating it as one ordinary block. For the underlying map always use its genuine restriction. Using an identity map in place of its auxiliary pairs in one version alone could invalidate the common matching.
\item \emph{Consecutive whole blocks.}
Use the divisions from all rows. Group maximal remaining runs
of whole blocks without introducing any further boundaries.
The resulting intervals $V$ consist
of consecutive whole blocks with the same transfer decisions at
every parameter in $V$. A required pair never crosses between blocks,
so no required pair is lost at the ends of $V$.

If a closing copy disappears, there is no return to attach.
If both closing copies and the whole body survive, transport the
body, the blocks and the return restricted to $V\times V$. Retain
the order and omission data in the original parameter, even when
the new local orientation is reversed.

It remains to consider a uniform break of the body with both
closing copies present. Its first and last ends now belong to
different path pieces. Join these by the stored map on
$V\cap\rho^{-1}(V)$ and its image, splitting at the endpoints of
these intervals. Each piece has only one end incident with this
return. A walk that uses it cannot reach a second return through
the broken body. Further breaks can only shorten the paths. The
same reasoning applies when the body has just one row and its
copies separate.
\end{enumerate}
An intact closed path has no pending ends, because a new spine uses none of the copies that just transferred. If a path is opened, one of its ends may later participate in a new link. 
\emph{Why the same walk lifts in every witnessing version.}
Paths preserve the old path rule. In a moving block opened by a
division, the within-block rule still holds because the chain
was cut at its periodic omissions. In a uniformly broken body
the rule permitting a single return suffices. Intact closed paths
keep their permissions. Thus a walk allowed after transfer lifts
to a walk allowed before transfer.

For a positive-length walk, every used copy has a unique preimage.
Two consecutive transported links meet at a common old level by
Lemma~\ref{armlemma}. Consequently all $r$ witnessing versions
give the same old walk, of exactly the same length.
More explicitly, let $\mathcal V^{+}(W)$ be the set of versions
allowing a particular walk just after transfer to scale $i$, before
the first round. Use $\mathcal V^{-}$ for the witness sets at the
end of the preceding scale. Taking the inverse image of each used
copy defines a map $\pi$ independent of the version. We have
\[
  \mathcal V^{+}(W)\subseteq\mathcal V^{-}(\pi W),
  \qquad |\pi W|=|W|.
\]
Consequently $|W|+1\le 2^{m-|\mathcal V^{-}(\pi W)|}
\le 2^{m-|\mathcal V^{+}(W)|}$ for a walk with a witness.
The zero-length case is immediate.

\paragraph{Counting intervals.}
Here are bounds which do not count all the moving blocks of intact closed paths. Put \(R_{\max}=2^m\). There are \(O(Q_{i-1}+\beta_i)\) geometric transfer boundaries and new link domains before subdividing for the versions. In one version each transfer endpoint on a specified copy meets
at most two incident interval rows and possibly a singleton row. A division opens at most two moving blocks there. An opened block has at most \(mR_{\max}\) row occurrences. A further division propagated in either direction visits at most this many occurrences, because the opened list is a path. There are only linearly many touched blocks and intervening
runs in the number of divisions plus the original number of
closed paths. Each opened block is charged to a division, and
all other blocks are kept together between successive divisions.
A cut propagated inside an opened block stops there. On a
uniform interval \(V\) we need at most \(R_{\max}\) old positions and the endpoints of the single restricted return and its image. Equivalently, on each opened path put the cut parameters of all its occurrences on one interval, and for every resulting interval keep at most its number of occurrences in new rows. These estimates give at most \(O(m(1+mR_{\max})^3(Q_{i-1}+\beta_i))\) rows and link pieces before the rounds, allowing the two copies and endpoints by a constant factor.

Within a round count paths, closed paths and pending maps, without counting every row of a path. A subdivision of a path at one parameter creates at most three paths regardless of its length. The involution partition costs \(O(m^2s')\). An external join needs only the overlay of the two ends on its own map. At most one end of any externally participating path is chosen, so a cut propagated to the other end cannot trigger a further chosen join. Internal nodes outside their connecting versions have the same property. In the connecting versions the middle costs one closed path and the two ends polynomially many paths in \(m\). Subtracting the treated pieces from each pending map uses at most linearly many extra endpoints in the number of restrictions. Consequently the factor in this count is \(m^{O(1)}\) per round.

After \(\lceil\log_{16/15}m\rceil\) rounds at most a \(1/m\) fraction of the actual pairs introduced at this scale is pending. Give these up, discarding unused auxiliary restrictions. The product of the factors is \(m^{O(\log m)}=2^{O(m)}\),
since \((\log m)^2=O(m)\). Up to this point we have counted paths.
Only now multiply by the row bound \(R_{\max}\). This gives \(Q_i\le 2^{O(m)}(Q_{i-1}+\beta_i)\).
\paragraph{Accounting for rejections.}
For a scale introducing $v$ actual pairs, the mean number of rejections
over the $m$ versions is at most
\[
  \underbrace{2v/m}_{\text{two ends}}+
  \underbrace{v/m}_{\text{periodic omissions}}+
  \underbrace{v/m}_{\text{block boundaries}}+
  \underbrace{v/m}_{\text{still pending}}=5v/m .
\]
The end and periodic rules omit versions for individual pairs.
At a later opening of a block, cutting at its periodic omissions
only removes pairs already rejected in that version or auxiliary
pairs. The same applies to a cut between blocks. Neither operation
creates a new charge.
The last two terms charge pairs lost in every version. Summing
over the scales gives $5N/m$ as an upper bound because each
segment is assigned at most once.

\paragraph{Obtaining an order.}
On an ordinary path use its common parameter. On a closed path keep the blocks in order along the common interval. Inside a moving block identify its elementary intervals with the first one by the appropriate inverse iterates of the increasing map in the direction of motion. Order by this common coordinate within the block. The two ends of any required moving return then have equal rank. In ordinary intervals use the parameter itself. Rescale each block into its own ordered real interval. A prefix consists of the completed blocks, which are consecutive, and at most one partial block, with one interval per elementary interval there. Use a disjoint interval of ranks for each successive block, leaving
positive gaps between the closures of different rank intervals.
At a division include both one-sided limits. For a fixed rank, at most two incident blocks and a possible singleton need attention. Within each there are at most \(m\) elementary intervals with strictly monotone coordinates. The prefix and its limiting levels therefore satisfy the third assertion of Lemma~\ref{ordlem}. This completes the proof of that lemma. \hfill\(\square\)

\subsection{Two tools for the final dissection}\label{tools}

\begin{lemma}[Separating a planar graph]\label{sepabstract}
In a planar graph on $V$ vertices one can remove $O(V/\sqrt T)$
vertices so that every remaining component has at most $T$ vertices,
for any integer $T\ge 2$.
\end{lemma}
\begin{proof}
We give the unweighted argument. Delete loops and repeated edges and
connect components by extra edges in a plane drawing if necessary.
Take a breadth-first tree and remove the smallest residue class of
depths modulo $b_T=\lceil\sqrt T\rceil$. This costs at most $V/b_T$
vertices. Each remaining band of consecutive depths can be treated
independently because adjacent vertices differ by at most one in
depth. When an earlier depth was removed, contract all vertices
through the last removed depth before the band to one auxiliary
root. This set is connected. Keep just the band and this root.
The original tree gives paths of length at most $b_T$ from the root.
For the first band use the original root if it is still present.

Give each band vertex mass one and the auxiliary root mass zero.
Skip graphs of total mass at most $T$. Triangulate each other
plane graph on the sphere by adding edges, simplifying multiple
edges while keeping the tree. Equivalently one can first simplify
and then add edges inside faces to a maximal simple plane graph.
There are at least three vertices. The dual edges of the nontree
edges form a tree on the faces. Indeed removing the primal tree from
the sphere leaves a connected complement, and Euler's formula gives
the correct number of edges. Assign each vertex mass to one incident
face. Root this dual tree. In order from leaves to root collect
the unassigned mass below and at the current face. Whenever the
amount exceeds $T$, select this face and pass zero to its parent.
The selected faces account for disjoint masses each exceeding $T$.
Deleting them leaves dual components of mass at most $T$.

Remove the primal tree paths to the three corners of every selected
face. All faces around a surviving vertex $x$ belong to a single
remaining dual component. Across a nontree edge this is immediate.
For an incident tree edge consider the subtree rooted at its child endpoint. The path from the tree root to any vertex in that subtree contains $x$, whether $x$ is the parent or the child. No vertex
there belongs to a selected face, since that would have removed $x$.
The dual edges of the cut around this subtree have even degrees
and only one is outside the dual tree, namely the dual of the
specified tree edge. The others therefore include a path in the
dual tree around the subtree connecting the two incident faces.
Every face on that path is incident to a vertex of the subtree, so the path avoids all selected faces. Adjacent surviving vertices share an
incident face, so their entire component has mass at most $T$.
Across all bands fewer than $V/T$ faces are selected when any are
selected. The further removals cost at most $3(b_T+1)V/T$. Dropping
the auxiliary roots cannot increase component sizes.
\end{proof}

\begin{lemma}[Restricting a partition]\label{clip}
Let $P$ be a region with $a$ turns. Restrict a finite partition
of the frame into masks with disjoint interiors to $P$. Suppose
at most $z$ distinct points strictly inside $P$ are turns of
partition parts. There is a binary dissection of $P$ into the
closures of the interior components of the restricted parts.
The complexity of a split, including its parent and both children,
is at most
\[
                        6a+54z+12.
\]
Every connected object strictly inside both $P$ and a single part
stays strictly inside one piece throughout.
\end{lemma}
\begin{proof}
Represent all masks on one finite grid. Two cells are adjacent
when they share a side. Thus connected sets of cells correspond
to connected interiors after taking the closure of their union.
In particular, mere diagonal contact does not join two components.

\paragraph{Counting turns in a union of cells.}
For a mask $U$ write $c(U)$ for the number of convex turns,
$r(U)$ for the number of reflex turns and $k(U)$ for the number
of interior components. Count a diagonal contact as two convex
turns. Then
\begin{equation}\label{turnaudit}
             c(U)+r(U)\le 2r(U)+4k(U).
\end{equation}
For a direct proof glue the occupied grid cells along shared sides,
keeping the two vertices at each diagonal contact separate. Let
$v,e,f$ count the vertices, edges and cells of the resulting complex.
The local contribution at a vertex to $4(v-e+f)$ is four minus
twice the number of incident edges plus the number of incident cells.
This is $1$ at a convex turn, $-1$ at a reflex turn and zero at
straight or interior points. The $f$ cell boundaries are independent
in the cycle space over the two-element field. Indeed, any nonempty
selection of cells has an exposed top edge. A spanning forest gives
cycle space dimension $e-v+k(U)$, with one basis cycle per edge
outside the forest. Thus $f\le e-v+k(U)$, proving~\eqref{turnaudit}.

\paragraph{Straight interfaces ending on the boundary.}
First separate the interior components of $P$ one at a time.
The total turn count is unchanged across such a separation, by
the convention at diagonal contacts. In one component trace the
cell sides between different partition parts. Any bend or junction
in the interior is a turn of at least one part, as is seen from
the four incident cells. Cut the interfaces at those marked
points and at every contact with the component boundary.
The resulting pieces are straight and have disjoint relative
interiors. Call a piece with both ends on the boundary a chord.
There may be arbitrarily many chords, but at most $4z$ other
pieces because each has an end at a marked point.

Temporarily forbid cell adjacencies across all chords.
Contract the resulting connected cell sets to vertices, joining
two distinct vertices when a chord separates incident cells in
the two sets. The graph is connected, since restoring all chord
adjacencies restores the component. A chord can have the same set
on both sides, for instance when it runs from a hole to the
outer boundary. Ignore the resulting loop in this graph but
\emph{keep its cell adjacencies forbidden} in the construction.

Choose a spanning tree and peel its leaves one at a time. At each
split separate the cell set of the current leaf from the union of
the remaining sets. The latter has connected interior because the
remaining tree is connected and its edges represent side contacts.
The only possible boundary inside the original component at this
stage is a union of straight chords without interior junctions.
Hence no reflex turn arises there. On the boundary of $P$, three
occupied quadrants can occur only at an original reflex turn.
By~\eqref{turnaudit}, each mask at this stage has at most $2a+4$
turns.

\paragraph{The other interfaces.}
In one cell set left by the chord step, continue to forbid all
chord adjacencies, including those for ignored loops. Now forbid
crossings of the other pieces, one whole piece at a time.
The cells on either side of such a piece form a connected chain
on that side. No other piece touches its relative interior.
In particular all its crossing adjacencies lie in a single cell
set before removal. Removing them increases the component count by
at most one. Indeed every newly separated component must contain
an endpoint of a removed adjacency, and those endpoints lie in
two connected chains.

There are therefore at most $1+4z$ final sets in the current
cell set. Separate these final sets in any binary order. A subunion
has at most $1+4z$ interior components. Its reflex turns occur only
at original reflex turns or at marked points. Elsewhere in the
interior of $P$ a straight interface alone cannot produce three
occupied quadrants. By~\eqref{turnaudit} its number of turns is at most
\[
              2(a+z)+4(1+4z)=2a+18z+4.
\]
Three times this bound covers a parent and its two children.

Once all interface adjacencies are forbidden, two cells are connected
exactly when they belong to the same interior component of one
restricted part. The temporary forbidden adjacencies are only used
to identify the sets. Each geometric split groups whole final sets.
A connected object in the two specified interiors lies in one
such final interior and hence in the interior of every ancestor.
\end{proof}

\subsection{Using the orders to cut the frame}\label{sweep}
Choose a version with at most \(5N/m\) rejected segments over the entire construction. At each scale also set aside any segment with an unsupported arm or a base at an endpoint of a row in that version. At each positive scale this costs \(O(Q_i)\) segments since every endpoint contains at most one base per port. In the analysis below, a surviving assigned segment has thus been supported and matched continuously since assignment. Segments set aside still take part in the geometry of the combs.

\paragraph{Regions of bounded size.}
A row occupies the part of its panel between two levels. This uses a constant number of sides, including the sides of the panel. Ignore pieces of zero area. Take the union for a path or a closed path and separate its interior-connected components, taking their closures. We call these components tiles. Each row contributes only constantly many components. There are \(O(Q_i)\) tiles, and the sides of each tile are covered by \(O(R_{\max})\) row sides. A surviving assigned segment is strictly inside one tile. The interiors of its arms lie at internal levels, and the two rows on the two sides of the base together cover an open neighborhood of that base. They occur in the same path or closed path. This explains why a mere choice of independent orders on the two sides of a spine would not suffice.

Use the planar graph of side adjacencies of tiles. Its planarity follows by contracting the connected sets of elementary rectangles in a common grid. For an integer \(T_0\ge2\) divide it into groups as follows. If there are \(V>T_0\) vertices, use Lemma~\ref{sepabstract} with threshold $T_0$. It removes \(O(V/\sqrt{T_0})\) vertices. Every remaining component has at most \(T_0\) vertices. Use each component as a group and each removed vertex as a separate group. When \(V\le T_0\) one group suffices. The common boundary between groups inside the frame is covered by the closed sides of removed tiles. Indeed otherwise two unremoved adjacent tiles would be in different components. At a vertex the same assertion follows by looking around the incident quadrants. Discard free segments meeting these boundaries. Each removed tile uses portions of $O(R_{\max})$ row sides.
Charge a whole row side once for the tile, even if it is split
into many shorter contacts. By Lemma~\ref{armlemma} the cost is at most
\begin{equation}\label{groupcost}
                        O(R_{\max} d_i Q_i/\sqrt{T_0}) .
\end{equation}
All other surviving segments are strictly in group interiors. At scale zero there is one group, the frame, ordered by height.

\paragraph{A sweep with marked points.}
Fix a group $A$ and a finite set $M_A$ of marked points in its
interior. In this construction $C_{\rm sw}$ can be bounded by a
fixed polynomial in $m,R_{\max},T_0$, independently of $\Lambda$
and $N$. Put the tiles of $A$ in any order and use
Lemma~\ref{ordlem} inside each tile, restricting the order from
the whole path even if some of its other tiles are elsewhere.
Use disjoint successive rank ranges with gaps between their
closures. A surviving assigned segment belongs to one tile, so
this rescaling preserves equality of the ranks of its two arms.

For a real number $u$ take the closure of the open part of rank
less than $u$ as the prefix at $u$. This includes whole tiles and
at most one partial tile. By the interval bound per row its boundary
is supported on $O(T_0R_{\max}(1+m))$ horizontal and vertical lines.
The same estimate holds for the two-dimensional difference between
two prefixes. An arrangement of $b$ such lines has $O((1+b)^2)$
elementary pieces in the frame, so any union of the elementary
rectangles has at most that order of complexity.

\paragraph{Selecting ranks.}
Use the rank of each marked point within a continuous open piece.
On a seam choose once and for all a limiting rank through one
incident open piece. Such a choice exists even at a point in a
row of zero area, by taking a neighboring piece of positive area.
There are finitely many pieces and the rank on a piece has a
continuous one-sided extension. If a point lies strictly inside the
difference between prefixes at $u$ and $v$, where $u<v$, its chosen
rank is in $[u,v]$. Indeed a neighborhood of the point lies in the
difference, so one may approach it within the chosen incident piece.
A strict violation of either inequality would persist on an open
subset of that neighborhood.

Sort the marks by rank. Select the rank at every $\Lambda^2$-th
position, merging repeated selections of the same rank. Write
$l_A$ for the number of distinct selected ranks. Then
\[
  \Lambda^2 l_A\le |M_A| .
\]
Strictly between successive selected values there are fewer than
$\Lambda^2$ marks, because any $\Lambda^2$ consecutive positions
contain a multiple of $\Lambda^2$. The same holds for the two
outer intervals, using $-\infty$ and $+\infty$ as sentinels.
An arbitrary number of marks may still have the same selected rank.

\paragraph{Which segments to charge at a selected rank.}
Fix a selected rank $u$. In each row include the levels at which
the rank equals $u$ or has a one-sided limit $u$. Include also
every level where membership in the prefix can change, including
a jump across $u$ or disagreement of a point with a one-sided
limit of membership. To see the bound, take all elementary
endpoints of the block whose rank range contains $u$, together
with its incident block ends. Inside each elementary interval
the rank is strictly monotone and continuous. All preceding blocks
are wholly before the cut and all following ones wholly after.
If $u$ is in a gap, only the division between the two runs can
matter. Include singleton divisions and both limiting sides.
Thus $O(1+m)$ levels per row suffice by Lemma~\ref{ordlem}.
On an ordinary path the rank is just the common parameter.

Use the closed level pieces, including their limiting endpoints.
Discard free segments meeting these pieces or any row side in
the group. This costs at most $C_{\rm sw}d_i$ by Lemma~\ref{armlemma}
and the scale-zero crossing estimate. For assigned segments charge
only contacts with the indicated level pieces. Contact with a port
alone is free. Each level meets only constantly many surviving
assigned segments. Inside its panel this follows from constant
levels on arms and strict monotonicity on each port. At a surviving
base the two supporting panels together fill a neighborhood, with
the base internal to both ports. Hence no third panel can contribute
a further contact there. Increasing $C_{\rm sw}$ by a fixed factor
covers both types of segment.

Each surviving assigned segment now has a neighborhood on one side
of the prefix boundary. Indeed the rank comparison is locally
constant at its two arm levels, which have the same rank. At the base
the two one-sided neighborhoods fit together. A free segment avoiding
the charged pieces and row sides stays within one row and cannot
change membership along its length. When no rank is selected there
is no cut to protect and no row-side charge.

\paragraph{Removing ties without accumulating boundaries.}
Thicken the indicated closed level pieces at each selected rank into
narrow closed rectangles with the pieces in their interiors. Choose
them disjoint from all surviving segments, which is possible by
compactness after the charges. A mark of that rank lies on one of
these pieces by the choice of its limiting rank, even if its own row
has zero area. Thus every such mark is in the interior of a covering
rectangle.

Peel off successive prefix differences in increasing order of rank.
At each step the unprocessed remainder is just the group minus
one prefix. Only inside the difference already peeled off do we set
aside the union of the covering rectangles for its two bounding
ranks, intersected with this difference. Sentinels have no covering
rectangles. The remaining two-dimensional part, if any, is called
active. This order of operations prevents the remainder from
accumulating the boundaries of earlier rectangles. All intersections
and differences use the mask convention of Section~\ref{algorithm}.

There are at most $l_A+1$ active regions. A mark interior to one of
them has rank strictly between the bounding ranks, since equality
was excluded by the covering rectangles. Thus it contains fewer
than $\Lambda^2$ marks in its interior. Every surviving segment is
strictly inside an active region. Each split uses the group boundary,
at most two prefixes and the coverings of at most two ranks.
Increasing $C_{\rm sw}$ by a fixed polynomial factor bounds each
split and each active region by $C_{\rm sw}$ turns, independently of
the number of selected ranks.

\paragraph{Assembling the scales.}
First form all groups. Process the scales in increasing order.
For each group mark all earlier active corners and all next-scale
group corners that lie strictly inside the group. At the final scale
replace the next-scale corners by one point on each segment still
surviving in the group. Coincident marks can be treated as one point.
Perform the sweep on the entire group once. Let $p_i$ count the
selected ranks summed over all groups at scale $i$. Subsequent
restrictions reuse the same cuts and the same charges.

An entry region at scale $i$ is the closure of an interior component
of the intersection of its group with one active region from each
earlier scale. The scale-zero entry is the frame. We claim that every
entry has $O(\Lambda^2+C_{\rm sw})$ turns, regardless of $i$.

For $i>0$ let $X$ be the most recent of the earlier active regions.
At a reflex turn of the entry, three incident quadrants are occupied.
Each mask in the intersection contains those three quadrants.
Moreover at least one mask has a reflex turn there, since four
occupied quadrants would lie in one interior component. Count the
turns of the present group and of $X$ first. At any remaining reflex
turn, $X$ contains all four quadrants, so the point is strictly
inside $X$. It is a turn of an earlier active region and was marked
in the group that produced $X$. There are at most $\Lambda^2$ such
distinct points. Apply~\eqref{turnaudit} with one component. This
proves the claim without a recurrence on the complexity of the
previous entry.

\paragraph{From one entry to the next.}
Restrict the local sweep to the entry, omitting empty pieces and
trivial splits. An entry and one local split together use only
$O(\Lambda^2+C_{\rm sw})$ supporting lines. Thus each restricted
step has complexity polynomial in $\Lambda+C_{\rm sw}$.
For an active region $Y$ let $P$ be its intersection with the
entry. A next-scale group turn strictly inside $P$ is strictly
inside $Y$, and was marked in its group at the current scale.
There are therefore at most $\Lambda^2$ such turn locations.
Apply Lemma~\ref{clip} to $P$ and the next-scale group partition.
The surviving segments in $P$ are strictly inside $P$ and inside
individual next-scale groups. The lemma preserves them and the
resulting pieces are exactly the next entries. Indeed the interior
of a finite intersection of masks is the intersection of their
interiors, also after taking the closure of the two-dimensional
part. A component of the smaller open set cannot cross between
components of the larger one. Taking the closure of an individual
interior component introduces no new interior points, as is seen
on the common grid.

At the last scale each $P$ has at most $\Lambda^2$ surviving
segments, since each has its own marked point in the interior of
$Y$. By disjointness and compactness choose disjoint small closed
boxes strictly inside $P$, each containing one such segment in
its interior. Separate the boxes and the remaining region in
one split. Each box adds four sides to the remainder and four
to its own leaf. This still gives polynomial complexity in
$\Lambda+C_{\rm sw}$, including all children. Each surviving
segment is now isolated in a distinct leaf.

\subsubsection{The choice of the scale ratio}\label{segfinish}
\begin{proof}[Completion of the proof of Theorem~\ref{segmentbound}]
First choose \(C_m=2^{O(m)}\) bounding the recurrence factor in Lemma~\ref{ordlem} and \(Q_0\). Let \(Z=\sum_{i=1}^{t_*} d_i Q_i\). From~\eqref{spinesum} we get
\[
 Z\le C_m\left(d_1Q_0+\frac{Z}{\Lambda}+2N\right)
          \le C_m\left((C_m+2)N+Z/\Lambda\right)
\]
when \(t_*>0\). For \(\Lambda\ge2C_m\) this gives \(Z\le D_m N\) with \(D_m=2C_m(C_m+2)\). Also \(\sum_{i>0} Q_i\le Z/\Lambda\) since \(d_i\ge \Lambda\). Both bounds are immediate for \(t_*=0\). Choose \(T_0\) a sufficiently large integer multiple of \((mR_{\max}D_m)^2\) to make the sum in~\eqref{groupcost} at most \(N/m\). Thus \(C_{\rm sw}=2^{O(m)}\) is now bounded independently of the remaining choice of \(\Lambda\).

Put $P_*=\sum_{i=0}^{t_*}d_i p_i$. Choose a common integer bound
$H=2^{O(m)}$, independently of $\Lambda$, large enough that
\begin{itemize}
\item the groups at scale $i$ have at most $H Q_i$ turns altogether,
and the active regions at that scale at most $H(Q_i+p_i)$,
\item a selected rank costs at most $H d_i$ segments, and support
and row endpoints at scale $i>0$ cost at most $H Q_i$.
\end{itemize}
Such a bound exists by the estimates for the groups and sweeps.
There are at most $O(Q_i)$ groups and each additional selected rank
gives at most one more active region.

Multiply $\Lambda^2p_i\le\sum_A|M_A|$ by $d_i$ and sum over the scales.
A next-scale group corner has weight $d_i=\Lambda d_{i+1}$ at its use.
All final segment marks together weigh at most $\Lambda N$.
An active corner at scale $j$ can be used in at most one group
interior per later scale. Its total later weight is at most
$\sum_{i>j}d_i\le d_j/(\Lambda-1)$. Consequently
\begin{align*}
 \Lambda^2P_* &\le H\Lambda Z+\Lambda N+
       \frac{H}{\Lambda-1}\bigl(d_0Q_0+Z+P_*\bigr)\\
 &\le E_m\left(\Lambda N+\frac{P_*}{\Lambda-1}\right),
 \qquad E_m=H(2D_m+C_m)+1 .
\end{align*}
Here we used $d_0 Q_0\le \Lambda NC_m$ and $Z\le D_mN$.
This also covers the case of one scale with no spines.

All constants on the right can be fixed before choosing $\Lambda$.
Take the least power of two at least
\[
           \max\{2,\ 2C_m,\ 2E_m,\ mHD_m,\ 2mHE_m\}.
\]
Then $\log\Lambda=O(m)$. Since $E_m/(\Lambda-1)\le\Lambda^2/2$,
we obtain
\[
 P_*\le\frac{2E_mN}{\Lambda},\qquad
 HP_*\le\frac Nm,\qquad
 H\sum_{i>0} Q_i\le\frac{HD_mN}{\Lambda}\le\frac Nm.
\]

The four losses just bounded give
\[
 \underbrace{5N/m}_{\text{matches}}+
 \underbrace{N/m}_{\text{group boundaries}}+
 \underbrace{N/m}_{\text{prefixes}}+
 \underbrace{N/m}_{\text{support and endpoints}}
 =\frac{8N}{m}.
\]
For $m=1000p$ this is $N/(125p)\le N/(100p)$. The number of sides per step is polynomial in \(\Lambda+C_{\rm sw}\), hence \(2^{O(m)}\). The same choice of $m$ gives a bound \(2^{cp}\) for a fixed sufficiently large integer \(c\). This proves the geometric statement.
\end{proof}

\end{document}